\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=2.6cm,bottom=2.6cm,left=3.35cm,right=3.35cm,heightrounded]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Matched bundles on the marked Witt site: classification, detection, and existence},
 pdfauthor={Lucas Duchet-Annez},pdfsubject={Arithmetic geometry and perfectoid spaces. Research preprint}}
\makeatletter
\def\@settitle{\begin{center}\baselineskip14pt\bfseries
 \uppercasenonmath\@title\@title\end{center}}
\def\@setauthors{\begin{center}\vspace{14pt}\normalsize
 \MakeUppercase{Lucas Duchet-Annez}\end{center}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\C}{\mathbf C}
\newcommand{\cO}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\cE}{\mathcal E}
\newcommand{\cL}{\mathcal L}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fp}{\mathfrak p}

\DeclareMathOperator{\Spa}{Spa}

\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\im}{im}
\title[Matched bundles on the marked Witt site]{Matched bundles on the marked Witt site:\\
classification, detection, and existence}
\author{Lucas Duchet-Annez}
\address{ORCID \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\date{December 2026}
\begin{document}
\begin{abstract}
We study matched bundles and generalized absolute shtukas on the marked
Witt--perfectoid site of arithmetic collision geometry (Hexagon
2612.05608); all results are proved within the
formalism of that paper. On the one-leg site, shtukas with constant finite
free integral boundary $C$ are classified, as a symmetric monoidal category,
by tuples consisting of $C$ and, at each allowed prime $q\neq 23$, a full
$\Z_q$-lattice in $C\otimes\Q_q$ and a bounded exhaustive increasing
filtration by $\Q_q$-subspaces; no freeness on the standard $\C_q$-slice is
assumed (Theorem~\ref{thm:one-leg}). On a two-label component at one prime
we study an explicit rank-two congruence shtuka with elementary edges, show
that it has no splitting into rank-one summands compatible with its
single-step vertices, and prove two rigidity results, under explicit
hypotheses, excluding three distinct single-step directions in rank two. On a single-prime component,
integral extension of a localized map between matched bundles is detected
on algebraically closed rank-one marked fields with maximal plus ring
(Theorem~\ref{thm:detect}), and matched bundles with constant boundary are
exactly the data on a covering presentation passing a pairwise comparison
test on geometric fields with arbitrary plus ring
(Theorem~\ref{thm:exist}). For finitely many cyclotomic marks in pairwise
distinct Frobenius orbits on a complete algebraically closed rank-one field
and constant saturated row conditions, the vector bundle theory of the
punctured Witt space gives one integral frame $H$, whose determinant is the
product $d$ of the tails, factoring through every finite truncation frame
$P_N$; hence
$\bigcap_N P_NB_m^r=HB_m^r$ for every Witt length $m\ge 1$
(Theorem~\ref{thm:periodic}). Finally, for the rows $X,Y,X+Y$ in rank two
the lattices $L(F)=\bigcap_NP_NB^2$ of Theorem~\ref{thm:periodic} admit no
pullback-compatible choice on the separated three-label site
(Theorem~\ref{thm:obstruction}).
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

In the arithmetic collision geometry of \cite{DA26b}, generalized absolute
shtukas are formulated as boundary-matched bundles on a marked Witt--perfectoid
site equipped with cyclotomic tail lines and partial Frobenius shifts. The
companion no-go theorem \cite{DA26e} shows that purely local single-prime
graph gluing cannot produce independent arithmetic directions $\Pi\times\Pi$;
understanding which matched bundles actually exist on the marked site
itself—and which local tests detect or obstruct them—is therefore a central
problem.

\subsection*{Setting}
We use the marked site of \cite[\S4.1]{DA26b} without change. For a map
$\lambda:I\to\{\text{primes }\neq 23\}$ the objects of the corresponding
component are, block by block, affinoid perfectoid spaces of
characteristic $p\in\im\lambda$ with one untilt (\emph{mark}) for each label
above $p$; the topology is generated by affinoid $v$-covers in one block at a
time. We call the component \emph{single-prime} if $\lambda$ is constant,
and the \emph{one-leg site} is the case $|I|=1$. We write $\cA$ for the Witt
structure ring, $\theta_{i,n}$, $I_{i,n}=\ker\theta_{i,n}$ for the translated
mark ideals \cite[\S4.3]{DA26b}, $K_{i,n}$ for the tail ideals of
\cite[Lemma~4.2]{DA26b} (so $K_{i,n+1}=I_{i,n}K_{i,n}$), $\cE$ for the
localization \cite[(4.2)]{DA26b} inverting all $K_{i,n}$ and the primes, and
$\sigma_i$ for the partial shift of \cite[\S11.4]{DA26b}, so that
$\sigma_i^*K_{i,n}=K_{i,n+1}$ and $\sigma_j^*K_{i,n}=K_{i,n}$ for $j\neq i$.
For $S\subset I$ we put $\sigma_S=\prod_{i\in S}\sigma_i$, that is,
$\sigma^m$ for the indicator vector $m$ of $S$ in the notation of
\cite[\S11.4]{DA26b}. A matched bundle $(C,M,\alpha)$ is as in
\cite[Definition~9.1]{DA26b}; using $\alpha^{-1}$ (\emph{inverse matching})
we regard $M$ as a finite locally free $\cA$-submodule of $C_{\cE}$ with
$M_{\cE}=C_{\cE}$. A generalized absolute shtuka
\cite[Definition~11.6]{DA26b} is then a matched bundle with
$(\sigma_i^*M)[1/I_{i,0}]=M[1/I_{i,0}]$ inside $C_{\cE}$ for every $i$; the
isomorphisms $\Phi_i$ are unique when they exist.

On a complete algebraically closed rank-one marked field $(F,V)$ of
characteristic $p$, with $V\subset F^\circ$ an open bounded valuation
subring, $\cA$ takes the value $B=W(V)$; we write $\varphi$ for Witt
Frobenius. For one mark, choosing compatible $p$-power roots of unity in its
untilt gives $\epsilon\in F$, $\mu=[\epsilon]-1$, tails
$k_h=\varphi^{h-1}\mu$ generating $K_{h}$ and primitive generators
$x_h=\varphi^h(\mu/k_0)$ of $I_h$, with $\varphi(k_h)=k_{h+1}=x_hk_h$
\cite[(4.1) and Lemma~4.2]{DA26b}.

\subsection*{Main results}

\begin{theorem}[One-leg classification]\label{thm:one-leg}
On the one-leg site, the category of generalized absolute shtukas whose
boundary is a constant finite free $\Z$-module $C$ is symmetric monoidally
equivalent to the category of tuples $(C,(L_q,F_{q,\bullet})_{q\neq 23})$,
where independently for each allowed prime $q$, $L_q\subset
V_q=C\otimes\Q_q$ is a full $\Z_q$-lattice and $F_{q,\bullet}$ is an
increasing $\Z$-indexed filtration of $V_q$ by $\Q_q$-subspaces with
$F_{q,j}=0$ for $j\ll0$ and $F_{q,j}=V_q$ for $j\gg0$. Morphisms of tuples
are homomorphisms $c:C\to C'$ with $c(L_q)\subset L'_q$ and
$c(F_{q,j})\subset F'_{q,j}$ for all $q,j$. In particular every such
shtuka is free on the standard $\C_q$-slice for every $q$.
\end{theorem}

\begin{theorem}[Rank-one detection]\label{thm:detect}
Let $\lambda$ be constant. Let $M\subset C_{\cE}$ and $M'\subset C'_{\cE}$ be
matched bundles on the component, in inverse matching coordinates, and let
$f:C_{\cE}\to C'_{\cE}$ be $\cE$-linear. Then $f(M)\subset M'$ if and only
if $f(M)\subset M'$ after pullback to every complete algebraically closed
rank-one marked field $(F,F^\circ)$ with maximal plus ring. In particular
$M=M'$ inside $C_{\cE}$ if and only if this holds at all such fields, and a
boundary map extends to a morphism of matched bundles if and only if it does
so at all such fields.
\end{theorem}

\begin{theorem}[Existence on covering presentations]\label{thm:exist}
Let $\lambda$ be constant and $r\ge0$. Let $\mathcal Y$ be a covering
presentation \textup{(}Definition~\ref{def:presentation}\textup{)} and let
$g_Y\in\GL_r(\cE(Y))$ be given for $Y\in\mathcal Y$. There is a finite
locally free $\cA$-submodule $M\subset\cE^r$ with $M|_Y=g_Y\cA^r$ for all
$Y\in\mathcal Y$ if and only if, for all $Y,Z\in\mathcal Y$
\textup{(}$Y=Z$ allowed\textup{)} and all pairs of marked maps $a:T\to Y$,
$b:T\to Z$ from $T=\Spa(F,V)$ with $F$ complete algebraically closed of rank
one and $V$ an \emph{arbitrary} open bounded valuation subring,
\[
   (a^*g_Y)^{-1}\,b^*g_Z\;\in\;\GL_r(W(V)).
\]
Such an $M$ is unique, and $(\Z^r,M,\mathrm{id})$ is a matched bundle.
Conversely, for every matched bundle with boundary $\Z^r$, the bounded
maximal-plus product rectangles on which $M$ is free form a covering
presentation.
\end{theorem}

\begin{theorem}[Determinant attainment via the periodic end]\label{thm:periodic}
Let $F$ be a complete algebraically closed nontrivially valued rank-one field
of characteristic $p$, $V=F^\circ$, $B=W(V)$ and $B_m=B/p^m$. Let
$k_i=[u_i]-1$ $(1\le i\le s)$ for principal units $u_i\neq1$ of $F$ whose
marks $x_{i,0}=\varphi(k_i)/k_i$ lie in pairwise distinct Frobenius orbits,
put $x_{i,t}=\varphi^t(x_{i,0})$, $f_{i,N}=\prod_{-N\le t<0}x_{i,t}$, and
let $U_i\in M_{h_i\times r}(\Z_p)$ have rows spanning a saturated rank-$h_i$
submodule of $(\Z_p^r)^\vee$. Let $P_N\in M_r(B)$ be a basis matrix of
$\{y\in B^r:U_iy\in f_{i,N}B^{h_i}\ \forall i\}$
\textup{(}Lemma~\ref{lem:finite-frames}\textup{)} and
$d=\prod_ik_i^{h_i}$. There is $H\in M_r(B)$ with
\[
  \det H \;=\; d \qquad\text{and}\qquad H \;=\; P_N A_N \quad (A_N\in M_r(B))
\]
for every $N\ge1$. Consequently, for every $m\ge1$,
\[
 \textstyle\bigcap_N P_NB_m^r=HB_m^r\quad\text{in }B_m^r,\qquad
 \bigcap_N P_NB^r=HB^r=\{y\in B^r:U_iy\in k_iB^{h_i}\ \forall i\}.
\]
\end{theorem}

\begin{theorem}[Three-leg obstruction]\label{thm:obstruction}
Fix an allowed prime $p$, three labels at $p$, constant boundary $\Z^2$ and
the rows $\ell_1=X$, $\ell_2=Y$, $\ell_3=X+Y$. For a complete algebraically
closed rank-one marked field $(F,F^\circ)$ whose marks lie in pairwise
distinct Frobenius orbits let
$L(F)=\{y\in W(F^\circ)^2:\ell_i(y)\in K_{i,0}\ \forall i\}$, the integral
lattice $\bigcap_NP_NB^2$ of Theorem~\ref{thm:periodic}. Let $\mathcal S$ be the
separated part of the component \textup{(}Definition~\ref{def:separated}\textup{)}.
There is no finite locally free $\cA$-submodule $M\subset\cE^2$ on
$\mathcal S$ whose pullback to every such field $(F,F^\circ)$ in $\mathcal S$
is $L(F)$.
\end{theorem}

\subsection*{Dependence on other work}
All statements are proved within the formalism of \cite{DA26b}, which we cite
by numbered results; we use \cite{Sch17} for the $v$-topology and the sheaf
property of the structure rings, \cite{Tat67} for Galois invariants of
$\C_q(n)$, and, for Theorems~\ref{thm:periodic} and~\ref{thm:obstruction},
the vector bundle theory of the punctured Witt space in \cite{SW20}.

\subsection*{Changes in version 2}
This version corrects and narrows version~1 after an independent review.
Main results are renumbered (v1 Theorems A--E are
Theorems~\ref{thm:one-leg}--\ref{thm:obstruction}).
\emph{Added:} the residue descent and jet arguments removing slice freeness
in Theorem~\ref{thm:one-leg} and the Witt-integrality step
(Lemmas~\ref{lem:residue-descent}--\ref{lem:integral}); full proofs of the
spreading and lifting lemmas (Lemmas~\ref{lem:spreading},
\ref{lem:lifting}); the gluing argument for Theorem~\ref{thm:exist}; the
construction of the periodic bundle in Theorem~\ref{thm:periodic}; a precise
statement of the non-splitting in Proposition~\ref{prop:nonsplit}.
\emph{Narrowed:} Theorems~\ref{thm:detect} and~\ref{thm:exist} are stated
for single-prime components only, and Theorem~\ref{thm:exist} concerns
matched bundles with constant boundary, without shift data; the rational
rigidity statements now carry explicit hypotheses
(Proposition~\ref{prop:rational-rigidity}); singleton rigidity is stated at a single field,
with an arbitrary plus ring (Proposition~\ref{prop:singleton}); Theorem~\ref{thm:obstruction} is now
stated as the non-existence of a pullback-compatible choice of the lattices
$L(F)=\bigcap_NP_NB^2$ of Theorem~\ref{thm:periodic} (the reduction modulo~$p$ is the method
of proof, not part of the claim); the abstract's ``full integral descent''
is replaced by the precise identity $\bigcap_NP_NB_m^r=HB_m^r$.
\emph{Withdrawn:} the v1 proposition on automatic orbit freeness (replaced by
the one-step Lemma~\ref{lem:one-step}); the moving-square assertion over a
perfectoid bidisc; the v1 remark on finer valuations and coverage; the
preamble of v1 \S6 on finite-precision implications and overlap tests; all
references to unpublished notes. The word ``unconditional'' is removed:
everything depends on \cite{DA26b}.

\section{Preliminaries}\label{sec:prelim}

\begin{lemma}[Fractions]\label{lem:fractions}
Let $X$ be an affinoid object of a component on which every $K_{i,n}$ is
principal, with chosen generators $k_{i,n}$ \textup{(}e.g.\ a product of
fields, by \cite[Lemma~4.2]{DA26b}\textup{)}. Every section $s\in\cE(X)$ can be
written $s=b/d$ with $b\in\cA(X)$ and $d$ a finite product of chosen
generators $k_{i,n}$ and a nonzero integer. On a product of fields
$X=\Spa(\prod_\alpha C_\alpha^+[1/t],\prod_\alpha C_\alpha^+)$ as in
\cite[Lemma~4.1]{DA26b} one has $\cA(X)=\prod_\alpha W(C_\alpha^+)$, so an
element $b/d$ of $\cE(X)$ lies in $\cA(X)$ if and only if each coordinate
$b_\alpha/d_\alpha$ lies in $W(C_\alpha^+)$.
\end{lemma}

\begin{proof}
By construction \cite[(4.2)]{DA26b}, $s$ is locally a fraction; by
quasi-compactness there is a finite affinoid $v$-cover $\{X_l\}$ with
$s|_{X_l}=b_l/d_l$, where $d_l$ is a product of local generators of finitely
many $K_{i,n}$ and an integer. Local generators differ from the chosen global
ones by units, so a common product $d$ of global generators and an integer
satisfies $ds|_{X_l}\in\cA(X_l)$ for all $l$. These elements agree on
overlaps in $\cE$, hence in $\cA$, since $\cA\to\cE$ is injective
\cite[after (4.2)]{DA26b}; they glue to $b\in\cA(X)$ with $s=b/d$ because
$d$ is regular. For the second assertion, $\cA(X)=W(\prod_\alpha
C_\alpha^+)=\prod_\alpha W(C_\alpha^+)$ since Witt vectors commute with
products, and divisibility by the regular element $d$ is checked
coordinatewise.
\end{proof}

\begin{definition}\label{def:rectangle}
Let $\lambda$ be constant with value $p$. A \emph{bounded maximal-plus
product} is an object $Y=\Spa(\prod_{\alpha\in S}\cO_{K_\alpha}[1/t],
\prod_{\alpha\in S}\cO_{K_\alpha})$ of the component, where the $K_\alpha$
are complete algebraically closed rank-one fields of characteristic $p$,
$t=(t_\alpha)$ with $0<|t_\alpha|<1$, and the mark of each label $i$ is given
by a primitive element $[a_i]-p$ with $a_i\in\prod_\alpha\cO_{K_\alpha}$ such
that $t^N/a_i$ and $a_i^N/t$ lie in $\prod_\alpha\cO_{K_\alpha}$ for some
$N$. Such $a_i$ is a topologically nilpotent unit, so $[a_i]-p$ defines an
untilt \cite[\S4.1]{DA26b}. The \emph{coordinates} of $Y$ are the marked
fields $(K_\alpha,\cO_{K_\alpha})$ with the marks $[a_{i,\alpha}]-p$. A
\emph{coordinate extension} of $Y$ is the bounded maximal-plus product
$Y'$ obtained by replacing each $K_\alpha$ by a complete algebraically closed
rank-one extension $K'_\alpha$, with the same $t$ and $a_i$; for
$S'\subset S$ we write $Y'_{S'}$ for the clopen piece indexed by $S'$.
\end{definition}

\begin{lemma}[Coordinate extensions are covers]\label{lem:v-cover}
For every coordinate extension $Y'\to Y$, the map $Y'\to Y$ is a $v$-cover.
\end{lemma}

\begin{proof}
Both spaces are affinoid, so it suffices to prove surjectivity
\cite[Definition~8.1]{Sch17}. Let $y\in Y$. The values $|e_{S'}|\in\{0,1\}$ of
the idempotents $e_{S'}$ ($S'\subset S$) define an ultrafilter $\mathcal U$,
and $|\cdot|$ factors through the valuation ring
$R=\prod_{\mathcal U}\cO_{K_\alpha}$, since $f-g$ is a multiple of
$1-e_{S'}$ when $f,g$ agree on $S'$. Let $Q=\bigcap_nt^nR$. If $f\in Q$ then
$|f|\le|t|^n$ for all $n$, so $|f|=0$ by continuity; if $f\notin Q$ then
$t^n\in fR$ for some $n$ and $|f|\ge|t|^n>0$. Thus $Q$ is the support, and
the valuation ring of $y$ on $\Frac(R/Q)$ contains $R/Q$, so it is the
localization of $R/Q$ at the center $\fm\ni t$. Put
$R'=\prod_{\mathcal U}\cO_{K'_\alpha}$ and $Q'=\bigcap_nt^nR'$. The map $R\to
R'$ is a local injection of valuation rings, and $Q'\cap R=Q$: an element of
$R\setminus Q$ divides a power of $t$ in $R$, hence is not in $Q'$, since $t$
is not a unit. Hence $R/Q\to R'/Q'$ is a local injection of valuation
domains, thus faithfully flat, and some prime $\fm'$ of $R'/Q'$ lies over
$\fm$. The valuation of $(R'/Q')_{\fm'}$ is continuous after inverting $t$,
because every element of $R'\setminus Q'$ divides a power of $t$, and it
restricts to the valuation of $(R/Q)_{\fm}$ on $\Frac(R/Q)$, since a
valuation ring of $\Frac(R/Q)$ containing $R/Q$ is the localization at its
center. This gives a point of $Y'$ over $y$.
\end{proof}

\begin{lemma}[Lifting]\label{lem:lifting}
Let $Y$ be a bounded maximal-plus product and $Z_1,\dots,Z_m\to Y$ affinoid
objects forming a $v$-cover. There are a coordinate extension $Y'$ and a
partition $S=\bigsqcup_kS_k$ such that each $Y'_{S_k}$ admits a map to $Z_k$
over $Y$. In particular, finitely many sheaves of modules on $Y$, each free
on the members of some $v$-cover \textup{(}e.g.\ finite locally free over
$\cA$ or over a quotient $\cA/I_{i,n}$\textup{)}, become free on every
$Y'_{S_k}$ for a suitable such $Y'$.
\end{lemma}

\begin{proof}
For $\alpha\in S$ the coordinate point lifts to a point of some $Z_{k(\alpha)}$;
replace it by its rank-one generalization, which still lies over the
coordinate point, and let $K'_\alpha$ be a completed algebraic closure of its completed residue
field, with its rank-one valuation and maximal plus ring. The composite
$\Spa(K'_\alpha,\cO_{K'_\alpha})\to Y$ is a rank-one point over the rank-one
coordinate point, hence equal to it, so it factors through the projection to
$K_\alpha$ and $K'_\alpha$ is an extension of $K_\alpha$. Let
$S_k=\{\alpha:k(\alpha)=k\}$ and $Z_k=\Spa(T,T^+)$. The image of $t$ in $T$ is
a topologically nilpotent unit, so for $f\in T$ there is $N$ with $t^Nf\in
T^+$, and the coordinate maps $T^+\to\cO_{K'_\alpha}$ ($\alpha\in S_k$)
assemble into a continuous map $T\to\prod_{S_k}\cO_{K'_\alpha}[1/t]$ over
$Y$. Marks of $Z_k$ are pulled back from $Y$, so this is a marked map. The
last assertion follows by taking for $Z_k$ finitely many affinoid members of
a cover on which the modules are free.
\end{proof}

\section{One-leg classification}\label{sec:one-leg}

Fix an allowed prime $q$, the one-leg component at $q$, and a shtuka
$(C,M)$ with constant boundary, $d=\operatorname{rk}C$, $V_q=C\otimes\Q_q$.
Let $D=\C_q$ with its standard mark. We use untilt notation: a marked field
over the one-leg component is a complete algebraically closed rank-one field
$H\supset\Q_q$, and marked maps are continuous field embeddings (by the
tilting equivalence and the description of marks in \cite[\S4.1]{DA26b}).
The plus rings are maximal unless said otherwise. The Galois group
$G_{\Q_q}$ acts on the marked object $D$ by automorphisms; $\chi$ denotes the
cyclotomic character.

\subsection{Residue descent}

\begin{lemma}[Residue descent]\label{lem:residue-descent}
Let $H$ be a complete algebraically closed rank-one extension of $D$.
\begin{enumerate}
\item If $c\in H$ satisfies $i(c)=i'(c)$ for all pairs of embeddings
  $i,i':H\to L$ over $D$ into complete algebraically closed rank-one fields
  $L$, then $c\in D$.
\item For every $g\in G_{\Q_q}$ there are such $L$ and embeddings $i,i'$ with
  $i'|_D=i|_D\circ g$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The map $\Spa H\to\Spa D$ is surjective and quasi-compact, hence a
$v$-cover \cite[Definition~8.1]{Sch17}, and $\cO$ is a $v$-sheaf on
perfectoid spaces \cite[Theorem~8.7]{Sch17}. Hence $D$ is the equalizer of
the two maps from $H$ to the ring of functions on the affinoid perfectoid
space $X=\Spa H\times_{\Spa D}\Spa H$. A rank-one point of $X$ gives, after
completing its residue field and taking a completed algebraic closure $L$,
two embeddings $H\to L$ over $D$; by hypothesis the two images of $c$ agree
there. So $f=\mathrm{pr}_1^*c-\mathrm{pr}_2^*c$ vanishes at every rank-one
point of $X$. Every point of the analytic space $X$ has a rank-one
generization with the same support, so $|f|$ vanishes everywhere, $f$ has
spectral norm $0$, and $f=0$ since $X$ is uniform.
(2) The base change of the surjection $\Spa H\to\Spa D$ along $\Spa H\to\Spa
D\xrightarrow{g}\Spa D$ is nonempty; a rank-one point of it gives $L,i,i'$.
\end{proof}

\subsection{Jets at one mark}
By local freeness choose a $v$-cover of $\Spa D$ on which $M$ is free, a
point of a nonempty member, and the completed algebraic closure of its
residue field with the rank-one valuation; this gives $H$ as in
Lemma~\ref{lem:residue-descent} with $M|_H$ free. Put
$B=W(\cO_{H^\flat})$ ($q$-typical), take the roots of unity defining
$\epsilon$ from $D$, and let $\mu,k_h,x_h$ be as in the introduction,
$W'=B[1/k_h:h\in\Z]$ and $E=W'[1/q]$. By Lemma~\ref{lem:fractions}, $M$ is a
free $B$-lattice in $E^d=V_q\otimes_{\Q_q}E$ with $EM=E^d$. For one label,
$\sigma^*$ on field objects is induced by the Frobenius of the tilt, which
acts on $B$ by $\varphi$ \cite[Remark~4.3]{DA26b}; hence the shift condition
reads $(\varphi M)[1/x_0]=M[1/x_0]$ in constant coordinates.

Fix $h\in\Z$, let $R=B_{(x_h)}$ and $t=k_{h+1}=\varphi^h\mu$.

\begin{lemma}\label{lem:local-ring}
The ideal $x_hB$ is prime with $B/x_hB\cong\cO_H$ via
$\theta_h=\theta\varphi^{-h}$, so $R/x_hR=H$. For $s\le h$, $k_s$ is a
unit in $R$; for $s>h$, $k_s\in tR^\times$; $x_s\in R^\times$ for $s\neq h$;
and $q\in R^\times$. In particular $t$ generates the maximal ideal of $R$,
and $E\subset R[1/t]$.
\end{lemma}

\begin{proof}
The first assertion is Fontaine's map \cite[\S4.3]{DA26b}. Since
$\epsilon^\sharp=1$ and $(\epsilon^{1/q^m})^\sharp$ is a primitive
$q^m$-th root of unity, $\theta_h(k_s)=(\epsilon^{q^{s-1-h}})^\sharp-1$
vanishes exactly for $s>h$, and
$\theta_h(x_s)=\theta(\varphi^{s-h}\xi)$, $\xi=\sum_{a<q}[\epsilon^{1/q}]^a$,
equals $0$ for $s=h$ and $q$ for $s>h$, while for $s<h$ it is nonzero because
$\theta_h(k_{s+1})\ne0$. Hence $x_s\notin x_hB$ for $s\neq h$, and
$k_{h+1}=x_hk_h$, $k_s=x_{s-1}\cdots x_{h+1}k_{h+1}$ give the claims; $q$ is
a unit as $\theta_h(q)\neq0$.
\end{proof}

Put $N=RM\subset R[1/t]^d$. Since $M$ has a basis matrix in $\GL_d(E)$ and
$E\subset R[1/t]$, there are $b<a$ with $t^aR^d\subset N\subset t^bR^d$. For
$j\in\Z$ let $U_j\subset H^d=V_q\otimes_{\Q_q}H$ be the image of
$t^{-j}(N\cap t^jR^d)$ in $(R/tR)^d$.

\begin{lemma}[Jets]\label{lem:jets}
There are unique $\Q_q$-subspaces $F_j\subset V_q$ with
$U_j=F_j\otimes_{\Q_q}H$. They increase with $j$, $F_j=0$ for $j<b$,
$F_j=V_q$ for $j\ge a$, $F_j=\{v\in V_q:t^jv\in N\}$, and $N$ is generated
over $R$ by the elements $t^jv$ with $v\in F_j$.
\end{lemma}

\begin{proof}
\emph{Base change.} Let $i:H\to L$ be a marked embedding and use $i(\epsilon)$
on $L$. The induced map $R_H\to R_L$ sends $t$ to $t$ and elements outside
$x_hB_H$ to units (compatibility of $\theta_h$). Since $M|_L$ is the
restriction of the sheaf $M$ to the object $\Spa L$, we have
$B_Li(M)=M|_L$ for \emph{every} marked map $i$, and $N_L:=R_LM|_L$. The map
$R_H/t^n\to R_L/t^n$ is free: lifts of an $H$-basis of $L$ span by successive
subtraction of leading terms, and are independent by looking at the first
nonzero $t$-adic degree of a relation, using that $t$ is regular with
$R_H/t=H$ and $R_L/t=L$. After multiplying by $t^{-b}$ everything takes place
in $(R/t^{a-b})^d$, and flat base change commutes with images and finite
intersections. Hence $U_j(N_L)=U_j(N)\otimes_{H,i}L$, and likewise for the
quotients $(N+t^lR^d)/(N+t^{l+1}R^d)$ used below.

\emph{Galois twist.} Let $g\in G_{\Q_q}$ and $i,i'$ as in
Lemma~\ref{lem:residue-descent}(2). Then $i'(\epsilon)=i(\epsilon)^{\chi(g)}$
and we claim $i'(t)=w\,i(t)$ with $w\in R_L^\times$ and $w\equiv\chi(g)
\pmod t$. Applying $\varphi^{-h}$ it suffices to show
$[\epsilon^{\chi}]-1\equiv\chi\mu\pmod{x_0^2B}$ for $\chi\in\Z_q^\times$.
For an integer $c\equiv\chi\pmod{q^r}$ write
$[\epsilon^\chi]=[\epsilon]^c[e]^{q^r}$ with $e=\epsilon^{(\chi-c)/q^r}$.
As $e^\sharp=1$, $[e]-1\in x_0B$, hence $[e]^{q^r}-1\in q^rx_0B+x_0^2B$;
also $[\epsilon]^c-1-c\mu\in\mu^2B\subset x_0^2B$ since $\mu=x_0k_0$. Thus
the class of $[\epsilon^\chi]-1-\chi\mu\in x_0B$ in $x_0B/x_0^2B\cong\cO_H$
lies in $\bigcap_rq^r\cO_H=0$. Since $k_0$ is a unit at $x_0$, this gives
the claim.

\emph{Descent of $U_j$.} Let $c$ be the reduced row echelon coordinates of
$U_j$ in a basis of $C$. For $i,i'$ over $D$ we have $i(t)=i'(t)$, and the
base change step gives $i(c)=i'(c)$; by
Lemma~\ref{lem:residue-descent}(1), $c$ has entries in $D$. For a twisted
pair, the subspace $U_j(N_L)$ does not change when the parameter is
multiplied by the unit $w$, so the echelon forms $i(c)$ and $i'(c)=i(g(c))$
coincide: $g(c)=c$ for all $g$. By \cite[\S3, Theorem~1]{Tat67},
$D^{G_{\Q_q}}=\Q_q$, so $U_j=F_j\otimes H$ with $F_j$ defined over $\Q_q$.
Multiplication by $t$ shows $F_j\subset F_{j+1}$, and the bounds on $N$ give
the extreme values.

\emph{Pure generators.} Let $v\in F_j$ with $j<a$. Then
$t^jv\in N+t^{j+1}R^d$. Suppose $t^jv\in N+t^lR^d$ with $j<l<a$. Dividing by
$t^l$ identifies $(N+t^lR^d)/(N+t^{l+1}R^d)$ with $(V_q/F_l)\otimes H$; let
$z$ be the class of $t^jv$. By the base change and descent steps, $z$ has
coordinates in $D$ with respect to a $\Q_q$-basis of $V_q/F_l$. For a twisted
pair, the class of $i'(t)^jv=w^ji(t)^jv$ computed with parameter $i(t)$ is
$\chi(g)^ji(z)$, while computed with parameter $i'(t)$ it is $i'(z)=i(g(z))$,
and changing parameter multiplies classes by $\chi(g)^l$. Hence
$g(z)=\chi(g)^{j-l}z$, i.e.\ $z$ is $G_{\Q_q}$-invariant in
$(V_q/F_l)\otimes D(l-j)$, so $z=0$ by \cite[\S3, Theorem~2]{Tat67}. By
induction $t^jv\in N+t^aR^d=N$. Conversely, for $n\in N\cap t^jR^d$, lifting
the coordinates of its leading term in $U_j=F_j\otimes H$ and subtracting
lowers $n$ into $N\cap t^{j+1}R^d$; after finitely many steps one reaches
$t^aR^d=t^aF_aR$. Hence the pure elements generate $N$, and
$F_j=\{v:t^jv\in N\}$ since $(F_j\otimes H)\cap V_q=F_j$.
\end{proof}

\begin{lemma}[Witt integrality]\label{lem:integral}
Let $s\in\Z$, $m\ge0$ and $b\in B$ with $b/k_s^m\in B_{(x_t)}$ for every
$t<s$. Then $b\in k_s^mB$. Consequently $W'\cap\bigcap_{t\in\Z}B_{(x_t)}=B$.
\end{lemma}

\begin{proof}
For $t<s$, $x_t$ divides $k_s$ exactly once at $x_t$
(Lemma~\ref{lem:local-ring}), so $x_t^m\mid b$ in $B_{(x_t)}$, hence in $B$
since $x_tB$ is prime. The $x_t$ are pairwise non-associate (their
quotients $\theta_t$ differ on the $k$'s), so for $r<s$ the product
$(k_s/k_r)^m=(x_r\cdots x_{s-1})^m$ divides $b$. Modulo $q$,
$\bar k_r=\bar k_0^{q^r}$, so $v(\bar b)\ge m(v(\bar k_s)-q^rv(\bar k_0))$
for all $r<s$, and $v(\bar b)\ge mv(\bar k_s)$; as $\cO_{H^\flat}$ is a
rank-one valuation ring, $\bar k_s^m\mid\bar b$. Write $b=k_s^mc+qb_1$ with
$c,b_1\in B$. Since $q$ is a unit in every $B_{(x_t)}$, $b_1$ satisfies the
same hypothesis. Iterating and summing by $q$-adic completeness gives
$b\in k_s^mB$. Every element of $W'$ has the form $b/k_s^m$, because
$k_r\mid k_{r+1}$; this gives the last assertion.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:one-leg}}

\begin{proof}[Proof of Theorem~\ref{thm:one-leg}]
\emph{The standard objects.} Given $(L,F_\bullet)$ at $q$, choose a
$\Z_q$-basis $e_1,\dots,e_d$ of $L$ adapted to the saturated sublattices
$L\cap F_n$ (split them successively over the discrete valuation ring
$\Z_q$), and let $n_i$ be the least $n$ with $e_i\in F_n$. Since $\cA$ is a
$\Z_q$-algebra on the $q$-component, we may put
\[
  M^{\rm st}(L,F)\;=\;\textstyle\sum_iK_0^{n_i}\,e_i\;\subset\;C_{\cE},
\]
with $K_0=K_{i,0}$ the tail ideal and negative powers fractional. It is
finite locally free, $M^{\rm st}_{\cE}=C_{\cE}$, and
$\sigma^*M^{\rm st}=\sum_i(I_0K_0)^{n_i}e_i$ agrees with $M^{\rm st}$ after
inverting $I_0$; so it is a shtuka. A change of adapted basis has
coefficients from $e_b$ to $e'_a$ vanishing unless $n'_a\le n_b$, hence
introduces only integral powers $K_0^{n_b-n'_a}$; thus $M^{\rm st}$ does not
depend on the basis. Doing this at every $q$ (the components are disjoint)
defines a functor from tuples to shtukas.

\emph{Step 1: the lattice.} Work on $H$ as above. Over $W'$, $x_0$ is a
unit, so $P_*=W'M$ is $\varphi$-stable, and $q^mW'^d\subset P_*\subset
q^{-m}W'^d$ for some $m$. Note $W'/qW'=H^\flat$, since the $\bar k_h$ are
nonzero elements of the maximal ideal of $\cO_{H^\flat}$. Put
$P_0=q^{-m}W'^d$ and $P_{n+1}=P_*+qP_n$. If $P_n=L_n\otimes_{\Z_q}W'$ for a
lattice $L_n$, the image of $P_*$ in $P_n/qP_n=(H^\flat)^d$ is a subspace
stable under the coordinatewise $q$-power map, so its reduced echelon
coordinates lie in $\F_q$; lifting an adapted basis of $L_n$ and multiplying
the complementary vectors by $q$ gives $P_{n+1}=L_{n+1}\otimes W'$. As
$P_*\subset P_n\subset P_*+q^nP_0$, we get $P_{2m}=P_*$, i.e.\
$W'M=L_q\otimes_{\Z_q}W'$ for a full lattice $L_q\subset V_q$, unique because
$W'$ is faithfully flat over $\Z_q$ (torsion-free with $W'/q\neq0$).

\emph{Step 2: the filtration.} Write $F^{(h)}_\bullet$ for the filtration of
Lemma~\ref{lem:jets} at index $h$. The isomorphism $\varphi:B_{(x_{h-1})}\to
B_{(x_h)}$ fixes $V_q$ and sends $k_h$ to $k_{h+1}$; for $h\neq0$ the shift
condition gives $MB_{(x_h)}=(\varphi M)B_{(x_h)}=\varphi(MB_{(x_{h-1})})$.
Hence $F^{(h)}=F^{(h-1)}$ for $h\neq0$. The basis matrix of $M$ and its
inverse involve finitely many $k_s$, all units in $B_{(x_h)}$ for $h$ large,
so $F^{(h)}$ is the standard filtration ($0$ in negative degrees, $V_q$ in
degrees $\ge0$) for all $h\ge0$. Put $F_{q,\bullet}=F^{(-1)}=F^{(h)}$ for
$h\le-1$.

\emph{Step 3: the formula on $H$.} Let $e_i,n_i$ be adapted to
$(L_q,F_{q,\bullet})$ and $M'=\bigoplus_iBk_0^{n_i}e_i$. Both $M$ and $M'$
span $L_q\otimes W'$ over $W'$. At $h\ge0$, $k_0$ is a unit in
$B_{(x_h)}$ and both localize to $B_{(x_h)}^d$. At $h\le-1$, $k_0\in
tB_{(x_h)}^\times$, so $M'B_{(x_h)}=\bigoplus_iB_{(x_h)}t^{n_i}e_i$, which is
$MB_{(x_h)}$ by Lemma~\ref{lem:jets}. Hence the transition matrix between
bases of $M$ and $M'$ and its inverse have entries in $W'$ and in every
$B_{(x_h)}$, hence in $B$ by Lemma~\ref{lem:integral}: $M|_H=M^{\rm
st}(L_q,F_{q,\bullet})|_H$.

\emph{Step 4: return to the site.} Equality of subsheaves of $C_{\cE}$ is
local, and $\Spa H\to\Spa D$ is a $v$-cover, so $M|_D=M^{\rm st}|_D$; in
particular $M|_D$ is free with basis $k_0^{n_i}e_i$. Now let $X$ be any
object of the $q$-component and $X'=\Spa(\prod_\alpha C_\alpha^+[1/t],
\prod_\alpha C_\alpha^+)\to X$ the cover of \cite[Lemma~4.1]{DA26b}. Each
untilt $C_\alpha^\sharp$ is complete algebraically closed over $\Q_q$, so
$\C_q$ embeds isometrically into it; $\cO_{\C_q}$ lands in the integrally
closed open ring $C_\alpha^{\sharp+}$, and these maps assemble continuously
into $\prod_\alpha C_\alpha^{\sharp+}$, the integral untilt of $X'$
\cite[Lemma~4.1]{DA26b}, because $q$ has the same absolute value in every
factor. By tilting this is a marked map $X'\to D$, so
$M|_{X'}=M^{\rm st}|_{X'}$ and therefore $M=M^{\rm st}(L_q,F_{q,\bullet})$
on the $q$-component. The tuple is recovered from $M^{\rm st}$ (by Steps 1
and 2 applied to it), so $M\mapsto(C,(L_q,F_{q,\bullet})_q)$ is well defined
and inverse to the functor above on objects.

\emph{Morphisms and tensor structure.} By \cite[Proposition~9.2]{DA26b} and
the remark after \cite[Definition~11.6]{DA26b}, morphisms of shtukas are the
boundary maps $c$ with $c(M)\subset M'$, and boundary maps of constant
lattices over the connected base are homomorphisms $C\to C'$
\cite[Lemma~2.1]{DA26b}. If $c(L_q)\subset L'_q$ and $c(F_{q,j})\subset
F'_{q,j}$, then in adapted bases $c$ has $\Z_q$-coefficients from $e_b$ to
$e'_a$ that vanish unless $n'_a\le n_b$, so $c(M^{\rm st})\subset M'^{\rm
st}$. Conversely $c(M)\subset M'$ gives $c(L_q)\subset L'_q$ over $W'$ by
faithful flatness, and $c(F_{q,j})\subset F'_{q,j}$ by
$F_j=\{v:t^jv\in N\}$ at $h=-1$. Tensor products of adapted bases add
degrees, giving tensor lattices and the filtration
$\sum_{i+j=n}F_i\otimes F'_j$; dual bases negate degrees, giving dual
lattices and the filtration $n\mapsto(F_{-n-1})^\perp$. These identifications
are compatible with the symmetry and unit constraints because all of them
are identities in boundary coordinates.
\end{proof}

\begin{remark}
No condition linking different primes appears: for instance
$L_q=q(C\otimes\Z_q)$ with the standard filtration at every $q$ is an object.
\end{remark}

\section{Multi-leg constructions and rigidity}\label{sec:multileg}

\subsection{A non-split rank-two congruence shtuka}

On a single-prime component with two labels $d,e$ at the prime $p$, write
$D=K_{d,0}$, $F=K_{e,0}$, $X=I_{d,0}$, $Y=I_{e,0}$, and take constant boundary
$\Z^2$ in coordinates $(u,v)$.
Define
\begin{equation}\label{eq:congruence}
  M(D,F) \;=\; \{(u,v)\in\cA^2 : v\in D,\ v-pu\in F\}.
\end{equation}
In auxiliary coordinates $a=v$, $b=v-pu$ (inverse $((a-b)/p,a)$ by regularity
of $p$), this is $N(D,F)=\{(a,b)\in D\oplus F:a\equiv b\pmod{p\cA}\}$.
Use inverse inclusion for matching.

\begin{proposition}[Freeness, elementarity, and the double step]\label{prop:congruence}
\leavevmode
\begin{enumerate}
\item $M(D,F)$ is a rank-two generalized absolute shtuka on the entire
  two-label component, with determinant ideal $DF$ and locally elementary
  positive single steps (including across changes of divisibility). It
  splits as $D\oplus F$ after inverting $p$.
\item On an affinoid where $D=(h)$, $F=(k)$ with $\bar h=\bar k$ modulo $p$,
  put $x=\varphi h/h$, $y=\varphi k/k$ (generators of $X,Y$) and
  $s=(y-x)/p\in\cA$. Then
  \[
    T \;=\; \begin{pmatrix}k&(h-k)/p\\0&h\end{pmatrix}
  \]
  is a basis matrix of $M(D,F)$, and the double step
  $M(XD,YF)=\varphi(M(D,F))\subset M(D,F)$ has matrix
  $T^{-1}\varphi(T)=\bigl(\begin{smallmatrix}y&-s\\0&x\end{smallmatrix}\bigr)$
  in the frames $T,\varphi(T)$. In the frame $T$ the single-step vertices
  are $M(XD,F)=T\,P_x(0)\cA^2$ and $M(D,YF)=T\,P_y(p)\cA^2$, where
  $P_z(c)=\bigl(\begin{smallmatrix}1&0\\c&z\end{smallmatrix}\bigr)$, and
  \[
    P_x(0)\begin{pmatrix}y&-s\\0&1\end{pmatrix}
    \;=\;\begin{pmatrix}y&-s\\0&x\end{pmatrix}\;=\;
    P_y(p)\begin{pmatrix}y&-s\\-p&1\end{pmatrix}.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(1)} On the native product cover choose generators $h,k$ of $D,F$.
Their reductions $\bar h,\bar k$ are regular in $\cA/p$. Split the product
into the clopen piece where $\bar k\mid\bar h$ and its complement. On the
first piece, lift $\bar h/\bar k$ to $c$; then $N(D,F)$ has basis
$(h,kc),\ (0,pk)$, since for $(hA_1,kB_1)$ the sole condition is
$B_1\equiv cA_1\pmod p$. On the complement, swap coordinates and generators.
These bases persist under arbitrary marked pullback (without flatness) and
give determinant $DF$ (accounting for the factor $p$ in the auxiliary change).

All four modules $N(D,F),N(XD,F),N(D,YF),N(XD,YF)$ are nested by inclusion,
with reverse maps given by multiplication by $X=(x)$ or $Y=(y)$; all squares
commute. To see that the first forward edge has elementary form $1\oplus x$
locally: if $\bar k\mid\bar h$, the vector $(0,pk)$ is a basis element at
both ends; if $\bar h\mid\bar k$ and $\overline{xh}\mid\bar k$, swap
coordinates and note the second source vector is a basis element at both
ends. In the crossing case $\bar h\mid\bar k$ and $\bar k\mid\overline{xh}$,
the source vector $(xh,kf)$ ($\bar f=\overline{xh}/\bar k$) has coefficients
$(f,(x-cf)/p)$ in the target basis $(hc,k),(ph,0)$ ($\bar c=\bar k/\bar h$).
If $c$ or $f$ is a unit we are done; otherwise at any local point where both
are nonunits, projecting to the Witt ring of the perfect residue field sends
$c,f$ into $(p)$ while $x$ becomes $p$ times a unit by primitivity, so
$(x-cf)/p$ is a unit. Thus every edge has a unit pivot and determinant $X$.
Simultaneous translation maps the congruence to $N(XD,YF)$, identifying the
double source integrally with Frobenius pullback.

\emph{(2)} Since $\bar h=\bar k$, $(h-k)/p\in\cA$ and
$\bar x=\bar h^{p-1}=\bar y$, so $s\in\cA$. The columns $(k,0)$ and
$((h-k)/p,h)$ of $T$ satisfy $v\in D$ and $v-pu\in F$ (the second has
$v-pu=k$), and $\det T=hk$ generates $DF$; by (1) and regularity of $hk$,
$T$ is a basis matrix. Simultaneous translation is Witt Frobenius
\cite[Remark~4.3]{DA26b} and $\varphi$ maps $M(D,F)$ onto $M(XD,YF)$. A
direct computation gives
$T^{-1}\varphi(T)=\bigl(\begin{smallmatrix}y&-s\\0&x\end{smallmatrix}\bigr)$.
For $T(\alpha,\beta)^t$ the $v$-coordinate is $h\beta$ and $v-pu=k(\beta-p\alpha)$,
so $M(XD,F)$ is cut out by $\beta\in x\cA$ and $M(D,YF)$ by
$\beta-p\alpha\in y\cA$; these are $T\,P_x(0)\cA^2$ and $T\,P_y(p)\cA^2$.
The displayed factorizations are matrix identities, using $y-ps=x$.
\end{proof}

\begin{proposition}[No splitting compatible with the single steps]\label{prop:nonsplit}
Let $T$ be an object of the component at which the two marks coincide
\textup{(}$I_{d,0}=I_{e,0}$ on $T$\textup{)}. There is no decomposition
$M(D,F)|_T=M_1\oplus M_2$ into locally free rank-one $\cA$-submodules such
that both single-step vertices decompose compatibly,
$M(XD,F)|_T=(M(XD,F)\cap M_1)\oplus(M(XD,F)\cap M_2)$ and likewise for
$M(D,YF)$. In particular $M(D,F)$ is not a direct sum of two rank-one
generalized absolute shtukas on any open containing such a point.
\end{proposition}

\begin{proof}
Pass to a field point $(F_0,F_0^\circ)$ of $T$ over which $M_1,M_2$ are free,
and let $A=W(F_0^\circ)/(x)$ with $(x)=X=Y$, a valuation domain whose
fraction field has characteristic $0$. Here $D=F=(h)$, and $p$-saturation of
$h\cA$ (its reduction is regular) gives $M(D,D)=h\cA^2$. In coordinates
$u=hU$, $v=hV$: $M(XD,D)$ is $V\in x\cA$ and $M(D,XD)$ is $V-pU\in x\cA$, so
their images in $M/xM=A^2$ are the rank-one direct summands $A(1,0)$ and
$A(1,p)$, which are distinct. If the decomposition existed, then
$M/xM=\bar M_1\oplus\bar M_2$ with $\bar M_k\cong A$, and each single-step
vertex $N\supset xM$ would satisfy $N/xM=(N\cap M_1)/xM_1\oplus(N\cap
M_2)/xM_2$; since $N/xM$ is a rank-one direct summand and each
$\bar M_k$ is torsion-free of rank one, $N/xM$ equals $\bar M_1$ or
$\bar M_2$. The two distinct images would then be $\bar M_1$ and $\bar M_2$,
so $A(1,0)\oplus A(1,p)=A^2$, forcing $\det\bigl(\begin{smallmatrix}1&1\\0&p
\end{smallmatrix}\bigr)=p\in A^\times$, which is false. A decomposition of
shtukas induces such a decomposition of the embedded vertices
$\sigma_d^*M=M(XD,F)$ and $\sigma_e^*M=M(D,YF)$.
\end{proof}

\begin{remark}
Objects as in Proposition~\ref{prop:nonsplit} exist on every two-label
single-prime component: a field with both marks equal to the same untilt.
\end{remark}

\subsection{One-step modifications on a field}

Let $(C_0,V)$ be a complete algebraically closed rank-one marked field
with an arbitrary open bounded valuation subring $V$, $B=W(V)$, and $x$ a
generator of a translated mark ideal. Then $B$ is a local domain,
$A=B/xB$ is the integral untilt, a valuation domain \cite[\S4.3]{DA26b},
$R=B_{(x)}$ and $R/xR=K=\Frac A$. Reduction to Witt vectors of the residue
field $k$ of $V$ sends the maximal ideal $\fm_B$ into $pW(k)$ and $x$ to $p$
times a unit, so $x\notin\fm_B^2$.

\begin{lemma}[One-step modifications]\label{lem:one-step}
\leavevmode
\begin{enumerate}
\item For every $K$-subspace $L\subset K^r$ of dimension $e$, $L\cap A^r$ is
  a free direct summand of $A^r$ of rank $e$ spanning $L$.
\item Let $P$ be a free $B$-module of rank $r$ in a $\Frac B$-vector space
  and $N$ an $R$-submodule with $xP_R\subset N\subset P_R$ and
  $\dim_K P_R/N=h$. Then $Q=P\cap N$ has a basis $e_1,\dots,e_{r-h},
  xe_{r-h+1},\dots,xe_r$ for a basis $(e_j)$ of $P$; $Q_R=N$ and
  $Q[1/x]=P[1/x]$. If instead $P_R\subset N\subset x^{-1}P_R$, then
  $Q=x^{-1}(P\cap xN)$ has the same properties.
\item If $P$ is free and $c=x_1\cdots x_s$ is a product of pairwise
  non-associate prime elements of $B$, then
  $P=P[1/c]\cap\bigcap_kP_{(x_k)}$.
\item If $F,G\in M_r(B)$ satisfy $FG=GF=xI$, there are $U,U'\in\GL_r(B)$
  with $UFU'=\operatorname{diag}(1,\dots,1,x,\dots,x)$ and
  $U'^{-1}GU^{-1}=\operatorname{diag}(x,\dots,x,1,\dots,1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Choose a basis matrix of $L$ and a maximal minor of least valuation;
it is nonzero, and normalizing the corresponding rows to the identity makes
all other entries quotients of maximal minors by it (Cramer's rule), hence in
$A$. The columns form a basis of $L\cap A^r$, complemented by the remaining
coordinate axes.
(2) $N/xP_R$ is a $K$-subspace of $P_R/xP_R=K^r$ of codimension $h$, and
$P/xP=A^r$. Lift a basis of $A^r$ adapted to the direct summand
$(N/xP_R)\cap A^r$ of (1) to a basis $(e_j)$ of $P$ (Nakayama, $B$ local).
Then $v=\sum c_je_j\in P$ lies in $N$ iff $c_j\in xB$ for $j>r-h$. Since
$N\supset xP_R$ and $N/xP_R$ is spanned by $\bar e_1,\dots,\bar e_{r-h}$,
$N=Q_R$. The backward case follows by applying this to $xN$.
(3) In a basis, if $b/c^m\in B_{(x_k)}$ then $x_k^m\mid b$ by primality, and
the powers of pairwise non-associate primes combine.
(4) If all entries of $F$ and $G$ lie in $\fm_B$ then $x\in\fm_B^2$, which is
false. If $F$ has a unit entry, change bases so $F=1\oplus F'$ and apply the
inverse changes to $G$; then $FG=GF=xI$ forces $G=x\oplus G'$ with
$F'G'=G'F'=xI$. If $G$ has a unit entry, exchange the roles. Induct.
\end{proof}

\begin{remark}
Version~1 stated an ``automatic orbit freeness'' proposition assembling
these steps along paths through prescribed local tables. Its table formalism
was not defined in that version, and the proposition is withdrawn.
Lemma~\ref{lem:one-step}(4) is used in Corollary~\ref{cor:grid}.
\end{remark}

\subsection{Rigidity of single-step directions}

Both results below use products in which one mark moves towards another.
All objects used exist on a single-prime component, since marks are
arbitrary untilts \cite[\S4.1]{DA26b}.

\begin{lemma}[Moving one mark]\label{lem:moving}
Let $\lambda$ be constant with value $p$, let $(F,F^\circ)$ be a complete
algebraically closed rank-one marked field, $b$ a label, and $x=[a]-p$ a
generator of $I_{b,0}$ with $a^\sharp=p$ in the untilt of $b$; normalize
$v(a)=1$. Let $\mathcal N$ be the set of integers $n\ge1$ with
$n\neq p^j/(p-1)$ for all $j\in\Z$.
\begin{enumerate}
\item Let $\Pi=\prod_{n\in\mathcal N}(F,F^\circ)$ with $t=a$, the marks of
  the labels $i\neq b$ equal to those of $F$ in every coordinate, and the
  mark of $b$ given by $y=([a(1+a^n)]-p)_n$. Then $\Pi$ is a bounded
  maximal-plus product, and at every coordinate of every coordinate
  extension of $\Pi$ the ideals $(y_n)$ and $(x)$ are distinct.
\item Let $\Pi'$ be a coordinate extension of $\Pi$ with coordinates $G_n$,
  $S\subset\mathcal N$, and $\mathcal U$ a nonprincipal ultrafilter on
  $\mathcal N$ with $S\in\mathcal U$. There is a complete algebraically
  closed rank-one marked field $\pi=(F_\infty,F_\infty^\circ)$ with marked
  maps $\pi\to\Pi'_S$ and $\pi\to F$; the latter is a $v$-cover.
\item If $w\in\prod_{n\in S}W(\cO_{G_n})$ is divisible by $x$ at every
  coordinate in some $T\in\mathcal U$, its image in $W(F_\infty^\circ)$ is
  divisible by $x$. Equivalently, an element of $\prod_{n\in
  S}W(\cO_{G_n})/x$ that is nonzero at $\pi$ is nonzero at all coordinates
  of some member of $\mathcal U$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $|a(1+a^n)|=|a|$, the bounds of Definition~\ref{def:rectangle}
hold with $N=2$. If $(y_n)=(x)$ in $W(\cO_G)$ for some extension $G$ of $F$,
the two untilts agree, so $\theta([1+a^n])=1$ in the untilt of $x$ and
$e=1+a^n$ is a compatible system of $p$-power roots of unity, $e=\epsilon^c$
with $c\in\Z_p\setminus\{0\}$. Then $n=v(e-1)=p^{1+v_p(c)}/(p-1)$, which is
excluded.
(2) Let $R=\prod_{\mathcal U}\cO_{G_n}$ (over $n\in S$),
$Q=\bigcap_ma^mR$, and let $F_\infty$ be a completed algebraic closure of the
$a$-adic completion of $\Frac(R/Q)$, with its rank-one valuation. The map
$\prod_{n\in S}\cO_{G_n}\to R/Q\to F_\infty^\circ$ is continuous and gives
$\pi\to\Pi'_S$. The diagonal embedding $F\to F_\infty$ is isometric, since
$f^k\mid a^m$ in $F^\circ$ if and only if this holds diagonally. The element
$(a(1+a^n))_n-a=(a^{n+1})_n$ lies in $Q$ because $\mathcal U$ is
nonprincipal, so the pulled-back mark of $b$ at $\pi$ is $([a]-p)$, the
pullback of $x$; the other marks are constant. Hence $\pi\to F$ is a marked
map, surjective onto a point, hence a $v$-cover.
(3) Write $w=we_T+w(1-e_T)$; the idempotent $e_T$ maps to $1$ at $\pi$.
\end{proof}

\begin{proposition}[Rational rigidity]\label{prop:rational-rigidity}
Let $\lambda$ be constant with value $p$, constant boundary $C=\Z^r$, and
$V=C\otimes\Q$.
\begin{enumerate}
\item \emph{(Diagonal.)} Let $J\subset I$ and let $(M_S)_{S\subset J}$ be
  finite locally free $\cA$-submodules of $C_{\cE}$ on the component with
  $M_{S\cup\{i\}}\subset M_S$ and $M_S/M_{S\cup\{i\}}$ locally free of rank
  one over $\cA/I_{i,0}$ for $i\in J\setminus S$ \textup{(}e.g.\ the
  embedded vertices $\sigma_S^*M$ of a shtuka whose single forward steps are
  elementary of rank one\textup{)}. Let $(F,F^\circ)$ be a complete
  algebraically closed rank-one marked field with $I_{i,0}=(x)$ for all
  $i\in J$, $K=W(F^\circ)/x\,[1/p]$, and $H_i\subset(M_\varnothing/xM_\varnothing)
  \otimes K\cong K^r$ the image of $M_{\{i\}}$, computed in a frame over an
  extension of $F$. If $\bigcap_{i\in J}H_i=0$, the hyperplanes $H_i$ take
  exactly $r$ distinct values, with linearly independent normals. In
  particular three distinct $H_i$ cannot occur in rank $2$.
\item \emph{(Global.)} Let $P\subset V\otimes\cA[1/p]$ be a locally free
  $\cA[1/p]$-submodule on the component and $\ell_i\in V^\vee\setminus0$
  ($i\in I$) with $\ell_i(P)\subset K_{i,0}\cA[1/p]$ and
  $\det P=\bigl(\prod_iK_{i,0}\bigr)\det(V\otimes\cA[1/p])$. Then the distinct
  lines among the $\Q\ell_i$ are linearly independent.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(1)} The modules $M_S\supset xM_\varnothing$ have images in
$M_\varnothing/xM_\varnothing$ that commute with field extension, so the
$H_i$ are well defined. Choose $J_0\subset J$ with $|J_0|=r$ and
independent normals, and let $b\in J\setminus J_0$; write the normal of $H_b$
as $\sum_{j\in J_0}c_jn_j$ and pick $j$ with $c_j\neq0$. We show $H_b=H_j$,
which proves the claim.

Apply Lemma~\ref{lem:moving} to $b$ and let $\Pi'$ be a coordinate extension
on whose pieces $M_\varnothing$, $M_{\{i\}}$ ($i\in J_0\cup\{b\}$), $M_{J_0}$,
$M_{J_0\cup\{b\}}$ and the rank-one $\cA/(x)$-modules
$M_\varnothing/M_{\{j\}}$ ($j\in J_0$) are free (Lemma~\ref{lem:lifting});
fix a nonprincipal ultrafilter and the piece $S$ in it. In these frames the
quotient maps $M_\varnothing\to M_\varnothing/M_{\{j\}}$ ($j\in J_0$) form an
$r\times r$ matrix over $\prod_{n\in S}W(\cO_{G_n})/x$; let $\Delta$ be its
determinant. At $\pi$ the quotient maps are the base change of those at $F$,
so $\Delta$ is nonzero at $\pi$; by Lemma~\ref{lem:moving}(3), $\Delta$ is
nonzero at all coordinates of some member of the ultrafilter, and we shrink
$S$ to it.
At a coordinate $n\in S$: the marks of $J_0$ equal $(x)$ and that of $b$ is
$(y_n)\neq(x)$. Each $M_{\{j\}}\supset xM_\varnothing$, and the
$M_{\{j\}}/xM_\varnothing$ ($j\in J_0$) are the kernels of $r$ forms on
$M_\varnothing/xM_\varnothing$ that are independent over the fraction field;
hence $\bigcap_{j\in J_0}M_{\{j\}}=xM_\varnothing$. As
$M_{J_0}\subset\bigcap_jM_{\{j\}}$ and both $M_{J_0}$ and $xM_\varnothing$
have determinant $x^r$ relative to $M_\varnothing$, $M_{J_0}=xM_\varnothing$.
Next $M_{J_0\cup\{b\}}\subset xM_\varnothing\cap M_{\{b\}}=xM_{\{b\}}$, since
$x$ is a nonzerodivisor on $M_\varnothing/M_{\{b\}}$, locally $\cong
\cA/(y_n)$; both sides have determinant $x^ry_n$, so they are equal. The
transition matrix between frames of $M_{J_0\cup\{b\}}$ and $xM_{\{b\}}$ is
thus invertible at every coordinate, hence over
$\prod_{n\in S}W(\cO_{G_n})$, so $M_{J_0\cup\{b\}}=xM_{\{b\}}$ on $\Pi'_S$.
Pulling back to $\pi$ and descending along the $v$-cover $\pi\to F$ gives
$M_{J_0\cup\{b\}}=xM_{\{b\}}$ at $F$. Now $J_1=(J_0\setminus\{j\})\cup\{b\}$
also has independent normals; moving $j$ instead gives
$M_{J_1\cup\{j\}}=xM_{\{j\}}$ at $F$. Since $J_1\cup\{j\}=J_0\cup\{b\}$, we get
$M_{\{b\}}=M_{\{j\}}$ and $H_b=H_j$.

\emph{(2)} For $S\subset I$ the pullback $P_S=\sigma_S^*P$ is a submodule of
the same constant module with $\ell_i(P_S)\subset K_{i,1}\cA[1/p]$ for $i\in
S$, $\ell_i(P_S)\subset K_{i,0}\cA[1/p]$ otherwise, and
$\det P_S=\prod_{i\in S}K_{i,1}\prod_{i\notin S}K_{i,0}$ relative to the
constant frame \cite[\S11.4]{DA26b}. Suppose the distinct lines are
dependent and take a minimal dependent set: independent $\ell_j$ ($j\in J$,
$|J|=k$) and $\ell_b=\sum_{j\in J}c_j\ell_j$ with all $c_j\neq0$; then
$k\ge2$, because two distinct lines are independent. Let $S=J\cup\{b\}$ and
let $F$ be a field at which all marks equal $(x)$. Then $K_{i,1}=xK_{i,0}$
and the generator of $K_{i,0}$ is a unit at $x$ (Lemma~\ref{lem:local-ring}),
so after extending $F$ a frame of $P_S$ has determinant $x^{k+1}w$ with
$x\nmid w$.

Move the mark of $b$ by Lemma~\ref{lem:moving}, with a coordinate extension
$\Pi'_S$ on which $P_S$ is free. At a coordinate, every section $v$ of $P_S$ has $\ell_j(v)\in
(x)$ for $j\in J$, hence $\ell_b(v)\in(x)$, and $\ell_b(v)\in(y_n)$; since
$(x)\ne(y_n)$ are prime in $W(\cO_{G_n})[1/p]$, $\ell_b(v)\in(xy_n)$. For a
frame of $P_S$ with entries in $p^{-e}\prod_nW(\cO_{G_n})$, $p^e\ell_b$ of the
frame is coordinatewise divisible by $xy_n$, hence by $xy$ in the product
($xy_n$ is $p$-saturated since its reduction is regular). At $\pi$, $y$
becomes $x$, so $\ell_b(P_S)\subset x^2\cA[1/p]$ at $\pi$ and, by descent
along $\pi\to F$, at $F$. The same argument with any $j\in S$ moving (the
remaining $k$ forms are again a basis with nonzero coefficients) gives
$\ell_j(P_S)\subset x^2\cA[1/p]$ at $F$ for all $j\in S$. Completing
$(\ell_j)_{j\in J}$ to a basis of $V^\vee$ shows that $x^{2k}$ divides
$x^{k+1}w$; cancelling in the domain $W(F^\circ)[1/p]$ gives $x\mid w$ since
$k\ge2$: a contradiction.
\end{proof}

\begin{example}
For the rows $u,v,u+v$ in rank $2$, the literal intersection
$P^{\rm lit}=\{y:\ell_i(y)\in K_{i,0}\}$ has, at a field with all three marks
equal and common tail $h$, $P^{\rm lit}=h\cA[1/p]^2$ and
$\sigma_S^*P^{\rm lit}=xh\cA[1/p]^2$ for $S$ the set of all three labels. Its
determinant has $x$-order $2$, not $3$, so $P^{\rm lit}$ fails the hypothesis
of Proposition~\ref{prop:rational-rigidity}(2); by that proposition no $P$
satisfies it for these rows, and by part~(1) no family of elementary rank-one
steps has these three distinct hyperplanes at such a field.
\end{example}

\section{Detection and existence on single-prime components}\label{sec:detect-exist}

Throughout this section $\lambda$ is constant with value $p$, so the
component has a single block. All objects, marks and maps are those of
\cite[\S4.1]{DA26b}. Recall that the boundary sheaf $C_\cA$ of a matched bundle is
pulled back from a lattice \cite[\S9.1]{DA26b}, hence finite locally free over
$\cA$; so are $C_\cE$, $M$ and $M_\cE$.

\begin{lemma}[Spreading]\label{lem:spreading}
Every affinoid object $X$ of the component admits a $v$-cover $D\to X$ and a
marked map $D\to Y$ to a bounded maximal-plus product $Y$
\textup{(}Definition~\ref{def:rectangle}\textup{)}.
\end{lemma}

\begin{proof}
Let $X=\Spa(R,R^+)$ with topologically nilpotent unit $t\in R^+$. By
\cite[Lemma~4.1]{DA26b} and its proof, for each point $x$ of $X$ there are a
complete algebraically closed rank-one field $C_x$, an open bounded
valuation subring $V_x\subset C_x$ and a map $\Spa(C_x,V_x)\to X$ whose
closed point maps to $x$. Let $J$ be the set of points of $X$. For $j\in J$
and a label $i$, the pulled-back mark is an untilt of $C_j$; choose $a_{ij}\in
C_j$ with $a_{ij}^\sharp=p$, so that $[a_{ij}]-p$ generates the mark ideal of
$W(V_j)$, and $a_{ij}\in\fm_{C_j}\subset V_j$. In the untilt $R_i^\sharp$ the
elements $t^\sharp$ and $p$ are topologically nilpotent units, so there is
$N$ with $|t^\sharp|^N\le|p|$ and $|p|^N\le|t^\sharp|$ at all points of
$X_i^\sharp$. Since $|a_{ij}|=|p|$ in $C_j^\sharp$, after enlarging $N$ the
elements $t^N/a_{ij}$ and $a_{ij}^N/t$ lie in $\fm_{C_j}\subset V_j$ for all
$i,j$.

Fix $j$. Let $\Lambda_j$ be the directed set of finitely generated
$\F_p$-subalgebras $A\subset V_j$ containing $t$, all $a_{ij}$, and all
$t^N/a_{ij}$, $a_{ij}^N/t$. For $A\in\Lambda_j$ the prime
$\fp_A=A\cap\fm_{V_j}$ contains $t\neq0$, so the Noetherian local domain
$A_{\fp_A}$ is not a field, and there is a discrete valuation ring
$\cO_A\subset\Frac A$ dominating it \cite[Tag~00PH]{Stacks}. Let $K_A$ be the
completion of an algebraic closure of $\Frac A$ with respect to the valuation
of $\cO_A$; it is a complete algebraically closed rank-one field of
characteristic $p$ and $A\to\cO_{K_A}$ is injective with $\fp_A\mapsto
\fm_{K_A}$; in particular $0<|t|<1$ in $K_A$. Choose an ultrafilter
$\mathcal U_j$ on $\Lambda_j$ containing all sets $\{A':A'\supset A\}$, and
put $R_j=\prod_{\mathcal U_j}\cO_{K_A}$, a valuation ring. The map $V_j\to
R_j$ sending $v$ to the class of $(v)_{A\ni v}$ is a ring homomorphism. It is
local and injective: units of $V_j$ become units, elements of $\fm_{V_j}$ lie
in $\fm_{K_A}$ for all $A$ containing them, and nonzero elements stay
nonzero. Let $Q_j=\bigcap_nt^nR_j$, a prime ideal. Every nonzero $v\in V_j$
divides a power of $t$ in $V_j$ \textup{(}as $C_j=V_j[1/t]$\textup{)}, hence
$V_j\cap Q_j=0$ because $t$ is not a unit in $R_j$. Thus $V_j\to R_j/Q_j$ is
a local injection of valuation rings, and every nonzero element of $R_j/Q_j$
divides a power of $t$. The fraction field of $R_j/Q_j$ is a residue field
of a valuation ring of the algebraically closed field $\prod_{\mathcal U_j}
K_A$, hence algebraically closed, and its valuation topology is the
$t$-adic one. Let $C'_j$ be its completion and $V'_j$ the closure of
$R_j/Q_j$, a valuation ring of $C'_j$ \cite[Ch.~VI, \S5, no.~3,
Prop.~5]{BouAC}; $C'_j$ is complete algebraically closed of rank one (the
rank-one valuation being the coarsening at the prime $\sqrt{tV'_j}$), and
$V'_j$ is open and bounded. The map $V_j\to V'_j$ is a local injection of
valuation rings.

Put
\[
D=\Spa\Bigl(\prod_jV'_j[1/t],\prod_jV'_j\Bigr),\qquad
Y=\Spa\Bigl(\prod_{(j,A)}\cO_{K_A}[1/t],\prod_{(j,A)}\cO_{K_A}\Bigr),
\]
with marks $[a_{ij}]-p$ on $D$; $Y$ is indexed by
pairs $j\in J$, $A\in\Lambda_j$, with parameter $t$ and marks $[a_i]-p$,
$a_i=(a_{ij})_{(j,A)}$. Since $t^N/a_{ij}$ and $a_{ij}^N/t$ lie in every
$A$, $Y$ is a bounded maximal-plus product, and $D$ is an object by the proof
of \cite[Lemma~4.1]{DA26b}. The coordinatewise maps $V_j\to V'_j$ give a
marked map $D\to X$ through $\Spa(\prod_jV_j[1/t],\prod_jV_j)$, and the
composite of the projections $\prod_{(j,A)}\cO_{K_A}\to\prod_jR_j\to
\prod_jR_j/Q_j\to\prod_jV'_j$ sends $t\mapsto t$ and $a_i\mapsto
(a_{ij})_j$, so it gives a marked map $D\to Y$. Finally $D\to X$ is
surjective: the closed point of the $j$-th coordinate of $D$ maps to the
closed point of $\Spa(C_j,V_j)$, because $V'_j\cap C_j=V_j$ \textup{(}a
valuation ring is maximal for domination\textup{)}, hence to $j$. As $D$ and
$X$ are affinoid, $D\to X$ is a $v$-cover \cite[Definition~8.1]{Sch17}.
\end{proof}

\begin{remark}
The plus rings $V_j$ of the points of $X$ are in general not maximal, while
those of $Y$ are. This is why Theorem~\ref{thm:detect} is a statement about
matched bundles on the whole component: on a single object with non-maximal
plus ring, rank-one maximal-plus tests do not detect integrality. For
example, if $V\subsetneq F^\circ$ and $b\in F^\circ\setminus V$, then
$[b]\in\cE(\Spa(F,V))$ \textup{(}since $k_1[b]\in W(V)$, the Witt
components of $k_1$ lying in $\fm_F$\textup{)}, $[b]\notin W(V)$, but $[b]\in
W(F^\circ)$.
\end{remark}

\begin{definition}\label{def:presentation}
A \emph{covering presentation} is a collection $\mathcal Y$ of bounded
maximal-plus products such that every bounded maximal-plus product $Y$
admits a coordinate extension $Y'$ and a finite partition $S=\bigsqcup_kS_k$
of its index set with every $Y'_{S_k}$ isomorphic to a member of
$\mathcal Y$. A \emph{chart} of an object $U$ is a marked map $U\to Y$ with
$Y\in\mathcal Y$.
\end{definition}

\begin{lemma}\label{lem:charts}
If $\mathcal Y$ is a covering presentation, every object of the component
has a $v$-cover by objects admitting charts.
\end{lemma}

\begin{proof}
It suffices to treat an affinoid object $X$. Take $D\to X$ and $D\to Y$ as
in Lemma~\ref{lem:spreading}, and $Y'$, $S_k$ as in
Definition~\ref{def:presentation}. The maps $Y'_{S_k}\to Y$ form a cover by
Lemma~\ref{lem:v-cover}, hence so do their base changes $D\times_YY'_{S_k}\to
D$, and each $D\times_YY'_{S_k}$ maps to $Y'_{S_k}$, which is isomorphic to a
member of $\mathcal Y$.
\end{proof}

\begin{lemma}[Integrality is local]\label{lem:local-integral}
Let $U$ be an object, $\{U_l\to U\}$ a cover and $s\in\cE(U)$ with
$s|_{U_l}\in\cA(U_l)$ for all $l$. Then $s\in\cA(U)$. Likewise, for
$\cA$-submodules $N,N'$ of a sheaf of $\cE$-modules with $N$ locally
generated by sections, $N\subset N'$ holds if it holds on a cover.
\end{lemma}

\begin{proof}
The sections $s|_{U_l}$ agree on overlaps in $\cE$, hence in $\cA$ since
$\cA\to\cE$ is injective \cite[after (4.2)]{DA26b}; they glue to $a\in\cA(U)$
\cite[Theorem~8.7]{Sch17}, and $a=s$ because $\cE$ is a sheaf. The second
assertion is the vanishing of $N\to(N+N')/N'$, which is local.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:detect}]
Necessity is clear. Assume $f(M)\subset M'$ at all rank-one maximal-plus
fields. By Lemma~\ref{lem:local-integral} it suffices to prove $f(M)\subset
M'$ over every affinoid object $X$.

\emph{Step 1: bounded maximal-plus products.} Let $Y$ be one. By
Lemma~\ref{lem:lifting} there are a coordinate extension $Y'$ and a finite
partition $S=\bigsqcup_kS_k$ such that $C_\cA$, $C'_\cA$, $M$ and $M'$ are
free on each $Y'_k=Y'_{S_k}$. Choose bases; then $M=g\cA^r$, $M'=g'\cA^{r'}$
with $g\in\GL_r(\cE(Y'_k))$, $g'\in\GL_{r'}(\cE(Y'_k))$, and $f$ is a matrix
$\phi$ over $\cE(Y'_k)$. The inclusion $f(M)\subset M'$ on $Y'_k$ means
$h=g'^{-1}\phi g\in M_{r'\times r}(\cA(Y'_k))$. By
Lemma~\ref{lem:fractions} this is checked coordinatewise, and the $\alpha$-th
coordinate of $h$ is the matrix of $f$ at the rank-one maximal-plus field
$(K'_\alpha,\cO_{K'_\alpha})$, where it is integral by hypothesis. Hence
$f(M)\subset M'$ on every $Y'_k$, so on $Y$ by Lemma~\ref{lem:v-cover} and
Lemma~\ref{lem:local-integral}.

\emph{Step 2: affinoid objects.} Take $D\to X$ and $D\to Y$ as in
Lemma~\ref{lem:spreading}. Since $M,M',f$ are defined on the whole component,
the inclusion on $Y$ restricts to the inclusion on $D$, and it descends along
the cover $D\to X$ by Lemma~\ref{lem:local-integral}.

For $M=M'$ apply this to $f=\mathrm{id}$ in both directions. For a boundary
map $c:C\to C'$ apply it to $f=c_\cE$; by \cite[Proposition~9.2]{DA26b}
morphisms of matched bundles are exactly the boundary maps whose
localization carries $M$ into $M'$.
\end{proof}

\begin{remark}
The single-prime hypothesis enters only through
Lemmas~\ref{lem:v-cover}--\ref{lem:spreading}, which use one block with one
parameter $t$. The mixed-prime case, in which a cover is a finite grid of
covers in several blocks, is not treated here.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:exist}]
\emph{Necessity.} If $M$ exists and $a:T\to Y$, $b:T\to Z$ are as in the
statement, then $M(T)=(a^*g_Y)W(V)^r=(b^*g_Z)W(V)^r$ inside $\cE(T)^r$, so
$(a^*g_Y)^{-1}b^*g_Z\in\GL_r(W(V))$.

\emph{Overlap equality.} Assume the test. Let $u:U\to Y$ and $v:U\to Z$ be
two charts of an affinoid object $U$, and
$h=(u^*g_Y)^{-1}v^*g_Z\in\GL_r(\cE(U))$. Let $U_1=\Spa(\prod_\alpha
C_\alpha^+[1/t],\prod_\alpha C_\alpha^+)\to U$ be the cover of
\cite[Lemma~4.1]{DA26b}. Each coordinate $T_\alpha=\Spa(C_\alpha,C_\alpha^+)$
is a field as in the statement, with arbitrary $C_\alpha^+$, and the test for
the composites $T_\alpha\to U\rightrightarrows Y,Z$ says that the
$\alpha$-th coordinates of $h$ and $h^{-1}$ are integral. By
Lemma~\ref{lem:fractions}, $h,h^{-1}\in M_r(\cA(U_1))$, and by
Lemma~\ref{lem:local-integral}, $h\in\GL_r(\cA(U))$. Hence
$u^*g_Y\cA(U)^r=v^*g_Z\cA(U)^r$. By covering, the same holds for every object
$U$ with two charts.

\emph{Construction.} For an object $U$ let $M(U)$ be the set of $s\in
\cE(U)^r$ such that $s|_{U'}\in u^*g_Y\cA(U')^r$ for every $U'\to U$ and every
chart $u:U'\to Y$. This is a sub-presheaf of $\cE^r$, and it is a sheaf by
Lemma~\ref{lem:local-integral} applied to the entries of $(u^*g_Y)^{-1}s$.
If $u:U\to Y$ is a chart, then $M(U')=u^*g_Y\cA(U')^r$ for all $U'\to U$: the
inclusion $\subset$ is the definition, and $\supset$ is overlap equality on
$U''\to U'$ for the chart through $u$ and any other chart. Thus $M$ is free of
rank $r$ on every object with a chart, so it is finite locally free by
Lemma~\ref{lem:charts}, and $M_\cE=\cE^r$ because the $g_Y$ are invertible
over $\cE$. Taking $u=\mathrm{id}_Y$ gives $M|_Y=g_Y\cA^r$. If $M'$ is another
such module, $M'|_U=u^*g_Y\cA_U^r=M|_U$ for every object $U$ with a chart, so
$M'=M$ by Lemma~\ref{lem:charts}. With inverse matching,
$(\Z^r,M,\mathrm{id})$ is a matched bundle.

\emph{Converse.} Let $(\Z^r,M,\alpha)$ be a matched bundle and $Y$ a bounded
maximal-plus product. By Lemma~\ref{lem:lifting} there are $Y'$ and
$S=\bigsqcup S_k$ with $M$ free on every $Y'_{S_k}$; each $Y'_{S_k}$ is a
bounded maximal-plus product on which $M$ is free.
\end{proof}

\begin{remark}
Theorem~\ref{thm:exist} concerns matched bundles only. Whether a module $M$
produced by it is a generalized absolute shtuka is a separate condition on
$\sigma_i^*M$, and we do not formulate a presentation-level test for it.
We do not know whether the test in Theorem~\ref{thm:exist} can be restricted
to maximal plus rings; the example after Lemma~\ref{lem:spreading} shows that
its proof cannot be, since integrality on a single object is not detected by
its rank-one maximal-plus points.
\end{remark}

\begin{proposition}[Singleton rigidity at a field]\label{prop:singleton}
Let $T=\Spa(F,V)$ be a complete algebraically closed rank-one marked field
with one label at $p$ and an arbitrary open bounded valuation subring $V$;
put $B=W(V)$, let $\xi=x_0$ generate the mark ideal and $\nu=k_0$ generate
$K_0$, so $\varphi(\nu)=\xi\nu$. Let $L\subset\cE(T)$ be a free rank-one
$B$-submodule with $L[1/p,1/K]=\cE(T)$ and $(B\varphi(L))[1/\xi]=L[1/\xi]$.
Then $L=p^a\nu^hB$ for unique $a,h\in\Z$.
\end{proposition}

\begin{proof}
Recall $\cE(T)\subset W(F)[1/p]$, since every tail has unit zeroth Witt
component in $F$. Let $x$ generate $L$. Then $\varphi(x)=wx$ with $w$ a unit
of $B[1/\xi]$. Since $B/\xi B=V^\sharp$ is a domain, $\xi$ is prime in $B$,
and a divisor in $B$ of a power of $\xi$ is a unit times a power of $\xi$;
hence $w=u\xi^h$ with $u\in B^\times$, $h\in\Z$. Put $y=x/\nu^h$, so
$\varphi(y)=uy$. Let $a=\ord_py$ in $W(F)[1/p]$ and $z=p^{-a}y\in
W(F)^\times$. Let $t\in\{z,z^{-1}\}$ and $u'\in\{u,u^{-1}\}$ correspondingly,
so $\varphi(t)=u't$. Write $t=b/(p^cd)$ with $b\in B$, $c\ge0$ and $d$ a
product of tails. From $t=\varphi^{-1}(u')\varphi^{-1}(t)$ we get
$t=w_N\varphi^{-N}(t)$ with $w_N\in B^\times$, so
$p^ct\varphi^{-N}(d)=w_N\varphi^{-N}(b)\in B$ for all $N\ge0$. Since $B$ is
$p$-saturated in $W(F)$ \textup{(}if $pw\in W(V)$ with $w\in W(F)$, the Witt
components of $w$ have $p$-th powers in $V$, hence lie in $V$\textup{)},
$t\varphi^{-N}(d)\in B$. Reducing
modulo $p$, $\bar t\,\bar d^{\,p^{-N}}\in V$ with $\bar d\neq0$, and
$|\bar d|^{p^{-N}}\to1$, so $|\bar t|\le1$. Then $t_1=(t-[\bar t])/p$
satisfies $t_1\varphi^{-N}(d)\in W(F^\circ)$ for all $N$, by $p$-saturation of
$W(F^\circ)$, so the same estimate gives $|\bar t_1|\le1$; iterating gives
$t\in W(F^\circ)$, so $z\in
W(F^\circ)^\times$. Reducing $\varphi(t)=u't$ modulo $p$ gives $\bar t^{\,p-1}=
\bar u'\in V^\times$, so $\bar t$ and $\bar t^{-1}$ are integral over $V$,
hence $\bar t\in V^\times$. Suppose $c\in B$ and $t=c+p^rs$ with $s\in
W(F^\circ)$, $r\ge1$. Then $p^r(\varphi(s)-u's)=u'c-\varphi(c)\in B$, so
$\varphi(s)-u's\in B$ by $p$-saturation, and $\bar s^{\,p}-\bar u'\bar s\in V$
is a monic equation for $\bar s$ over $V$; thus $\bar s\in V$ and
$t\equiv c+p^r[\bar s]\bmod p^{r+1}$. By induction and $p$-adic completeness
of $B$, $t\in B$. Hence $z\in B^\times$ and $L=Bx=p^a\nu^hB$. Uniqueness:
$h$ is the $\xi$-order of $w$, and $a=\ord_p(x/\nu^h)$.
\end{proof}

On the one-leg site, rank-one shtukas with constant boundary are classified
globally by Theorem~\ref{thm:one-leg}; Proposition~\ref{prop:singleton} is
the pointwise statement at fields with arbitrary plus ring.

\section{Determinant attainment via the periodic end}\label{sec:periodic}

In this section $F$, $V=F^\circ$, $B=W(V)$, $B_m=B/p^m$, $u_i$, $k_i$,
$x_{i,t}$, $f_{i,N}$, $U_i$, $h_i$ and $d$ are as in
Theorem~\ref{thm:periodic}, and $D_N=\prod_if_{i,N}^{h_i}$. Thus
$k_i=f_{i,N}\varphi^{-N}(k_i)$ and $d=D_N\prod_i\varphi^{-N}(k_i)^{h_i}$. The ring
$B$ is a local domain with $B/pB=V$, and $\varphi$ is an automorphism of $B$.

\begin{lemma}\label{lem:marks-prime}
Each $x_{i,t}$ is primitive of degree one, $B/x_{i,t}B$ is the valuation
ring of an untilt of $F$, and $x_{i,t}\notin\fm_B^2$. If the marks
$x_{i,0}$ lie in pairwise distinct Frobenius orbits, the elements $x_{i,t}$
\textup{(}all $i$, all $t\in\Z$\textup{)} are pairwise non-associate primes
of $B$.
\end{lemma}

\begin{proof}
Since $x_{i,0}=\sum_{j<p}[u_i]^j$, its reduction modulo $p$ is
$(u_i-1)^{p-1}\in\fm_F\setminus0$, and its image in $W(\bar k)$, $\bar k$ the
residue field of $V$, is $p$. Hence $x_{i,0}$, and every $\varphi^t(x_{i,0})$,
is primitive of degree one \cite[(4.1)]{DA26b}, so $B/x_{i,t}B$ is the
valuation ring of the corresponding untilt, a domain. As $W(V)\to W(\bar k)$
maps $\fm_B^2$ into $p^2W(\bar k)$, $x_{i,t}\notin\fm_B^2$. Two primitive
elements of degree one generating different ideals are non-associate. For
$i\neq i'$ the ideals differ by the orbit hypothesis. For fixed $i$ and
$t<t'$, put $e=u_i^{p^t}$ and $s=t'-t>0$, so that $x_{i,t}=x_e$ and
$x_{i,t'}=\varphi^s(x_e)=x_{e^{p^s}}$ by Lemma~\ref{lem:orbits}(1), whose proof
is independent of this section. If $x_{i,t'}B=x_{i,t}B$, the same lemma gives
$e^{p^s}=e^\alpha$ with $\alpha\in\Z_p^\times$, so $e^\gamma=1$ for the unit
$\gamma=p^s-\alpha\in\Z_p^\times$, hence $e=(e^\gamma)^{\gamma^{-1}}=1$, which
contradicts $u_i\neq1$.
\end{proof}

\begin{lemma}[Finite frames]\label{lem:finite-frames}
Assume the marks lie in pairwise distinct Frobenius orbits and let $N\ge0$.
The module $\Lambda_N=\{y\in B^r:U_iy\in f_{i,N}B^{h_i}\ \forall i\}$ is free of
rank $r$, with a basis matrix $P_N\in M_r(B)$ such that $\det P_N\in
D_NB^\times$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:marks-prime} and since $B$ is a domain, divisibility by
the product $f_{i,N}$ of pairwise non-associate primes is equivalent to
divisibility by each factor, so $\Lambda_N$ is the intersection of the
modules $\{y:U_iy\in xB^{h_i}\}$ over the pairs $(i,x)$ with $x=x_{i,t}$,
$-N\le t<0$, each prime $x$ occurring for exactly one $i$. We impose these
conditions one at a time. Suppose $\Lambda=PB^r$ with $\det P\in eB^\times$,
where $e$ is a product of primes of the list not associate to the next prime
$x=x_{i,t}$. Let $O=B/xB$, a valuation ring with fraction field $K$, and
$\bar Q=\overline{U_iP}\in M_{h_i\times r}(O)$. Since the rows of $U_i$ span
a saturated submodule, some $h_i$-minor of $U_i$ is a unit of $\Z_p$; since
$\bar e\neq0$, $\bar P$ is invertible over $K$, so $\bar Q$ has rank $h_i$.
Choose a set $J$ of $h_i$ columns whose minor $\delta\neq0$ has the least
valuation. By Cramer's rule $\bar Q_J^{-1}\bar Q$ has entries in $O$, so after
permuting columns $\bar Q=\bar Q_J(1\mid G)$ with $G\in M(O)$, and
$\{\bar z\in O^r:\bar Q\bar z=0\}=\{\bar z:\bar z_J=-G\bar z_{J^c}\}$. Lift $G$
to $\tilde G$ over $B$. The unimodular change of variables
$w_J=z_J+\tilde Gz_{J^c}$, $w_{J^c}=z_{J^c}$ identifies
$\{z\in B^r:U_iPz\in xB^{h_i}\}$ with $\{w:w_J\in xB^{h_i}\}$, which has
basis matrix $\operatorname{diag}(x1_{h_i},1_{r-h_i})$. Hence
$\Lambda\cap\{y:U_iy\in xB^{h_i}\}=PSB^r$ with $S\in M_r(B)$, $\det
S\in x^{h_i}B^\times$. Starting from $P=1_r$, after all steps we obtain
$P_N$ with $\det P_N\in D_NB^\times$.
\end{proof}

\subsection{The punctured Witt space}
Fix a pseudo-uniformizer $\varpi\in F$ and let $\mathfrak Y=\Spa
B\setminus\{x_{\bar k}\}$, where $x_{\bar k}$ is the closed point
\textup{(}$p=[\varpi]=0$\textup{)}. For rationals $0<a\le b$ let
\[
\mathfrak Y_{[0,b]}=\{|p|^b\le|[\varpi]|\neq0\},\qquad
\mathfrak Y_{[a,\infty]}=\{|[\varpi]|\le|p|^a\neq0\},
\]
rational open subsets of $\mathfrak Y$, and $\mathfrak Y_{[a,b]}$ their
intersection; on each the ring of functions is a complete Tate ring, so a
function that vanishes at no point is a unit. Any $\mathfrak Y_{[0,b]}$ and
$\mathfrak Y_{[a,\infty]}$ with $a\le b$ cover $\mathfrak Y$. We write
$\mathfrak Y_{[a,\infty)}=\mathfrak Y_{[a,\infty]}\setminus\{[\varpi]=0\}$ and
call $\{[\varpi]=0\}\subset\mathfrak Y$ the point $\infty$; $\varphi$ acts on
$\mathfrak Y$ and preserves $\infty$; in the notation of \cite[\S12]{SW20},
$\mathfrak Y$ is $\mathcal Y$ for $C^\flat=F$, the sets above are
$\mathcal Y_{[0,b]}$, $\mathcal Y_{[a,\infty]}$, the radius is
$\kappa=\log|[\varpi]|/\log|p|$, and $\kappa\circ\varphi=p\kappa$. Fix a section
$\bar k\to V$ of the residue map \textup{(}it exists as $F$ is algebraically
closed\textup{)}, so that $L=W(\bar k)[1/p]$ embeds in the functions on
$\mathfrak Y_{[a,\infty]}$. We use the following results, for $F$
algebraically closed and $a>0$:
\begin{enumerate}
\item[(Y1)] \cite[Theorem~13.2.1]{SW20}, due to
  \cite[Th\'eor\`eme~11.1.9, Corollaire~11.1.13]{FF18}: restriction from $\varphi$-modules over
  $\mathfrak Y_{[a,\infty]}$ to $\varphi$-modules over $\mathfrak Y_{[a,\infty)}$
  is an equivalence of categories;
\item[(Y2)] \cite[Theorem~13.4.1 and Remark~13.4.2]{SW20}, due to \cite{Ked04}: every
  $\varphi$-module over $\mathfrak Y_{[a,\infty)}$ is isomorphic to $N\otimes_L\cO$
  for an isocrystal $N$ over $\bar k$, and isocrystals over $\bar k$ form a
  semisimple category with simple objects $M_\lambda$, $\lambda\in\Q$
  \textup{(}Dieudonn\'e--Manin\textup{)};
\item[(Y3)] \cite[Lemma~13.3.1 and the proof of Corollary~13.5.5]{SW20}:
  $\varphi$-invariant functions on $\mathfrak Y_{[a,\infty)}$ are the elements
  of $H^0(X_{FF},\cO)=\Q_p$;
\item[(Y4)] \cite[Theorem~14.2.1]{SW20}, due to \cite[Theorem~3.6]{Ked19}: restriction is an equivalence from
  finite free $B$-modules to vector bundles on $\mathfrak Y$; in particular
  $H^0(\mathfrak Y,\cO)=B$.
\end{enumerate}

Write $x_{i,t}=[c_{i,t}]+pw_{i,t}$ with $c_{i,t}\in\fm_F\setminus0$ and
$w_{i,t}\in B^\times$ \textup{(}Lemma~\ref{lem:marks-prime}\textup{)}, and let
$\rho_{i,t}$ be the rational number with $|c_{i,t}|=|\varpi|^{\rho_{i,t}}$
\textup{(}$F$ is algebraically closed; $\rho_{i,t}=p^t\rho_{i,0}$\textup{)}. At a
point where $|[c_{i,t}]|\neq|p|$ the strong triangle inequality gives
$|x_{i,t}|\neq0$. Hence $x_{i,t}$ is a unit on $\mathfrak Y_{[0,b]}$ if
$b<1/\rho_{i,t}$, and on $\mathfrak Y_{[a,\infty]}$ if $a>1/\rho_{i,t}$. As
$t\to-\infty$, $1/\rho_{i,t}=p^{-t}/\rho_{i,0}\to\infty$; thus on each
$\mathfrak Y_{[0,b]}$ only finitely many $x_{i,t}$ with $t<0$ fail to be units,
and on $\mathfrak Y_{[a,\infty]}$ with $a>\max_i p/\rho_{i,0}$ all $x_{i,t}$ with
$t\ge-1$ are units.

\begin{lemma}[Near radius $0$]\label{lem:radius-zero}
For every $b$ there is $N(b)$ such that for $N\ge N(b)$ the elements
$\varphi^{-N}(k_i)$ and all $x_{i,t}$ with $t<-N$ are units on $\mathfrak
Y_{[0,b]}$. In particular $d/D_N=\prod_i\varphi^{-N}(k_i)^{h_i}$ is a unit there.
\end{lemma}

\begin{proof}
The second assertion was shown above. Since $[z]-1-[z-1]\in pB$ for $z\in V$
\textup{(}its reduction vanishes\textup{)}, $\varphi^{-N}(k_i)=[e_i^{1/p^N}]+pc$
with $e_i=u_i-1\neq0$ and $c\in B$. Choose a rational $\epsilon_i$ with
$|e_i|\ge|\varpi|^{\epsilon_i}$. On $\mathfrak Y_{[0,b]}$,
$|[e_i^{1/p^N}]|\ge|[\varpi]|^{\epsilon_i/p^N}\ge|p|^{b\epsilon_i/p^N}$, which
exceeds $|p|\ge|pc|$ as soon as $p^N>b\epsilon_i$ \textup{(}at points with
$p=0$ it is nonzero\textup{)}. So $\varphi^{-N}(k_i)$ vanishes nowhere on
$\mathfrak Y_{[0,b]}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:periodic}]
\emph{Step 1: the bundle on finite radii.} For $M\ge N$ we have
$\Lambda_M\subset\Lambda_N$, so $P_M=P_NA_{N,M}$ with $A_{N,M}\in M_r(B)$ and
$\det A_{N,M}\in\prod_{i}\prod_{-M\le t<-N}x_{i,t}^{h_i}B^\times$. By
Lemma~\ref{lem:radius-zero}, for $M\ge N\ge N(b)$ the matrix $A_{N,M}$ is
invertible on $\mathfrak Y_{[0,b]}$, so the subsheaf $P_N\cO^r\subset\cO^r$ on
$\mathfrak Y_{[0,b]}$ does not depend on $N\ge N(b)$. These subsheaves glue to
a vector bundle $\mathcal G_0$ on $\mathfrak Y_{[0,\infty)}=\bigcup_b\mathfrak
Y_{[0,b]}$ with an injection $j:\mathcal G_0\to\cO^r$, and
$\det\mathcal G_0=d\,\cO$ inside $\cO$ by Lemma~\ref{lem:radius-zero}, since
$\det P_N\in D_NB^\times$.

\emph{Step 2: Frobenius on the end.} Since the $U_i$ have constant entries,
$\varphi(\Lambda_{N+1})=\{y:U_iy\in\varphi(f_{i,N+1})B^{h_i}\}$ with
$\varphi(f_{i,N+1})=f_{i,N}x_{i,0}$, so $\varphi(\Lambda_{N+1})\subset\Lambda_N$ and
$\varphi(P_{N+1})=P_NC_N$ with $C_N\in M_r(B)$, $\det C_N\in\prod_i
x_{i,0}^{h_i}B^\times$. Fix $a>\max_ip/\rho_{i,0}$. On every $\mathfrak
Y_{[a',b']}$ with $a'\ge a$, $C_N$ is invertible, so for $N$ large the
subsheaf generated by $\varphi^*$ of $\mathcal G_0$, namely the one generated by
$\varphi(P_{N+1})$, equals $\mathcal G_0$ inside $\cO^r$. Thus
$\mathcal G_0|_{\mathfrak Y_{[a,\infty)}}$ is a $\varphi$-module and $j$ is
$\varphi$-equivariant for the standard structure on $\cO^r$. The line
$d\cO\subset\cO$ is the $\varphi$-module with basis $d$ and
$\varphi(d)=\delta\,d$, $\delta=\prod_ix_{i,0}^{h_i}$; it is the restriction of the
$\varphi$-module $\cL=\cO e$, $\varphi(e)=\delta e$, over $\mathfrak Y_{[a,\infty]}$,
where $\delta$ is a unit, and $e\mapsto d$ is an equivariant map $\cL\to\cO$.

\emph{Step 3: gluing.} By (Y1),
$\mathcal G_0|_{\mathfrak Y_{[a,\infty)}}$ extends to a $\varphi$-module $\mathcal
G_\infty$ over $\mathfrak Y_{[a,\infty]}$, $j$ extends to $j_\infty:\mathcal
G_\infty\to\cO^r$, and the equivariant isomorphism $\det\mathcal G_0\cong\cL$
over $\mathfrak Y_{[a,\infty)}$ \textup{(}both are $d\cO$ inside $\cO$\textup{)}
extends to an isomorphism $\det\mathcal G_\infty\cong\cL$ compatible with the
maps to $\cO$, by full faithfulness in (Y1). Gluing $\mathcal G_0$ and
$\mathcal G_\infty$ along $\mathfrak Y_{[a,\infty)}$ gives a vector bundle
$\tilde{\mathcal G}$ on $\mathfrak Y$ with $\tilde j:\tilde{\mathcal
G}\to\cO^r$ and an isomorphism $\psi:\det\tilde{\mathcal G}\cong\cO$ such that
$\det\tilde j=d\psi$: on $\mathfrak Y_{[0,\infty)}$ take $\psi=d^{-1}\det j$,
and on $\mathfrak Y_{[a,\infty]}$ the composite with $\cL\cong\cO$, $e\mapsto1$;
these agree on the overlap. By (Y4), $\tilde{\mathcal
G}$ is given by a free $B$-module of rank $r$ and $\tilde j$ by a matrix $H\in
M_r(B)$; $\psi$ sends the determinant of the basis to some $w\in
H^0(\mathfrak Y,\cO)^\times=B^\times$, so $\det H=dw$, and rescaling one basis
vector gives $\det H=d$.

\emph{Step 4: factorization.} Fix $N$ and a rational $b>\max(a,\max_i
1/\rho_{i,-N})$. On $\mathfrak Y_{[0,b]}$, $\tilde j(\tilde{\mathcal
G})=P_M\cO^r\subset P_N\cO^r$ for $M\ge\max(N,N(b))$. On $\mathfrak Y_{[b,\infty]}$,
$\det P_N\in D_NB^\times$ is a unit, so $P_N\cO^r=\cO^r$. Hence $\tilde j$
factors through the injection $P_N:\cO^r\to\cO^r$, and by full faithfulness
in (Y4), $H=P_NA_N$ with $A_N\in M_r(B)$.

\emph{Step 5: intersections.} Let $R=B$ or $R=B_m$. Every product $e$ of
the elements $x_{i,t}$ and $k_i$ is regular on $R$, because $\bar e\neq0$ in
the domain $V=B/p$. We claim $\bigcap_ND_NR=dR$ and $\bigcap_Nf_{i,N}R=k_iR$;
we treat the first. The inclusion $\supset$ follows from $d\in D_NB$. Let
$y\in\bigcap_ND_NR$. Modulo $p$, $v(\bar D_N)=v(\bar d)-v(\bar d^{\,p^{-N}})=
(1-p^{-N})v(\bar d)$, so $v(\bar y)\ge v(\bar d)$ and $\bar y=\bar d\bar c_0$
with $c_0\in B$. Then $y-dc_0=py_1$, and $py_1=D_Nw_N$ forces $\bar w_N=0$,
hence $p(y_1-D_Nw'_N)=0$ with $w_N=pw'_N$. For $R=B$ this gives
$y_1\in\bigcap_ND_NB$, and iterating with $p$-adic completeness gives $y\in
dB$. For $R=B_m$ it gives $y_1\in\bigcap_ND_NB_{m-1}$ modulo $p^{m-1}$, and
induction on $m$ gives $y\in dB_m$.

Now let $y\in\bigcap_NP_NR^r$, $y=P_Nz_N$. Since $H=P_NA_N$,
\[
  \adj(H)\,y=\adj(A_N)\adj(P_N)P_Nz_N=\det(P_N)\adj(A_N)z_N\in D_NR^r
\]
for all $N$, so $\adj(H)y=dc$ with $c\in R^r$, and $dy=H\adj(H)y=dHc$ gives
$y=Hc$ by regularity of $d$. Conversely $HR^r\subset P_NR^r$. Finally
$\bigcap_NP_NB^r=\bigcap_N\Lambda_N=\{y:U_iy\in\bigcap_Nf_{i,N}B^{h_i}\}=
\{y:U_iy\in k_iB^{h_i}\}$.
\end{proof}

\begin{corollary}[Grid of lattices]\label{cor:grid}
In the situation of Theorem~\ref{thm:periodic}, for $n\in\Z^s$ put
\[
  L_n=\{y\in B^r:\ U_iy\in\varphi^{n_i}(k_i)B^{h_i}\ \forall i\}.
\]
Then $L_n$ is free of rank $r$ with a basis matrix of determinant
$\prod_i\varphi^{n_i}(k_i)^{h_i}$, $\varphi(L_n)=L_{n+(1,\dots,1)}$, and for each
$i$, with $x=\varphi^{n_i}(x_{i,0})$, one has $xL_n\subset L_{n+e_i}\subset L_n$,
and the inclusion $L_{n+e_i}\subset L_n$ has elementary divisors $x$
\textup{(}$h_i$ times\textup{)} and $1$ \textup{(}$r-h_i$ times\textup{)}.
\end{corollary}

\begin{proof}
Replacing $u_i$ by $u_i^{p^{n_i}}$ replaces $k_i$ by $\varphi^{n_i}(k_i)$ and
keeps the hypotheses, so the first assertion is Theorem~\ref{thm:periodic}.
Since $\varphi$ is an automorphism of $B$ fixing the $U_i$,
$\varphi(L_n)=L_{n+(1,\dots,1)}$. As $\varphi^{n_i+1}(k_i)=x\varphi^{n_i}(k_i)$, the
two inclusions hold. Let $H_n$ be basis matrices; then $H_{n+e_i}=H_nE$ and
$xH_n=H_{n+e_i}E'$, so $EE'=E'E=x1_r$ and $\det E\in x^{h_i}B^\times$.
Since $x$ generates a translated mark ideal and $x\notin\fm_B^2$
(Lemma~\ref{lem:marks-prime}), Lemma~\ref{lem:one-step}(4) shows that $E$ is
equivalent to a diagonal matrix with entries $1$ and $x$; the number of
entries $x$ is $h_i$ by the determinant.
\end{proof}

\section{The three-leg obstruction}\label{sec:counterexample}

Fix an allowed prime $p$ and the component with three labels at $p$. For a
complete algebraically closed rank-one field $K$ of characteristic $p$ and a
principal unit $e\neq1$ of $K$ put $x_e=\sum_{j<p}[e]^j\in W(\cO_K)$. By the
description of marks at fields recalled in the introduction, every mark of a
marked field $(K,\cO_K)$ is $x_eW(\cO_K)$ with $e=\epsilon^{1/p}$ for a
compatible system $\epsilon$ of $p$-power roots of unity of the untilt, and
then $K_{i,0}=([e]-1)W(\cO_K)$ and $x_{i,0}=x_e$. We call $e$ a \emph{unit} of the
mark. Two marks lie in the same \emph{Frobenius orbit} if
$\varphi^t(I)=I'$ for some $t\in\Z$.

\begin{lemma}[Orbits]\label{lem:orbits}
Let $e,e'$ be principal units $\neq1$ of $K$ and $W=W(\cO_K)$.
\begin{enumerate}
\item $\varphi^t(x_e)=x_{e^{p^t}}$, and $x_eW=x_{e'}W$ if and only if
  $e'=e^\alpha$ for some $\alpha\in\Z_p^\times$. Hence the marks with units
  $e,e'$ lie in the same Frobenius orbit if and only if $e'=e^\beta$ for some
  $\beta\in p^{\Z}\Z_p^\times$.
\item If $K\subset K'$ is an extension of complete algebraically closed
  rank-one fields, marks of $K$ in distinct Frobenius orbits stay in distinct
  Frobenius orbits over $K'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The first claim follows from $\varphi[e]=[e^p]$. Let $\theta:W\to
\cO_{K^\sharp}$ have kernel $x_eW$. From $\theta(x_e)=0$, $\zeta=\theta([e])$ is a
primitive $p$-th root of unity, and $(\theta([e^{1/p^m}]))_m$ is a compatible
system of primitive $p^{m+1}$-th roots of unity, which determines $e$ under
$K=\varprojlim_{x\mapsto x^p}K^\sharp$. If $x_{e'}W=x_eW$, the same holds for
$e'$, and two compatible systems of primitive roots differ by a power
$\alpha\in\Z_p^\times$, so $e'=e^\alpha$. Conversely, if $e'=e^\alpha$, then
$\theta([e'])=\zeta^\alpha$ by continuity, so $\theta(x_{e'})=0$ and
$x_{e'}=x_ew$; here $w$ is a unit, since both $x_e,x_{e'}$ map to $p$ in
$W(\bar k)$. (2) If $\varphi^t(x_e)\in x_{e'}W(\cO_{K'})$, then $\varphi^t(x_e)$ is
killed by the restriction to $W$ of the map $\theta'$ with kernel
$x_{e'}W(\cO_{K'})$, which is the map with kernel $x_{e'}W$; so
$\varphi^t(x_e)W=x_{e'}W$ by (1).
\end{proof}

\begin{definition}\label{def:separated}
An object $U$ of the component is \emph{separated} if for every marked map
$\Spa(K,\cO_K)\to U$ from a complete algebraically closed rank-one field the
three marks lie in pairwise distinct Frobenius orbits. Separated objects are
stable under all maps $U'\to U$; the \emph{separated part} $\mathcal S$ is the
site of separated objects with the induced covers.
\end{definition}

For a separated field $(K,\cO_K)$ with units $e_1,e_2,e_3$ put $B=W(\cO_K)$,
$a=[e_1]-1$, $b=[e_2]-1$, $c=[e_3]-1$ and $L(K)=\{y\in B^2:y_1\in aB,\ y_2\in
bB,\ y_1+y_2\in cB\}$. By Theorem~\ref{thm:periodic} \textup{(}$r=2$, rows
$(1,0),(0,1),(1,1)$\textup{)}, $L(K)$ is free with a basis matrix of
determinant $abc$; since $\det$ characterizes bases among matrices with
columns in $L(K)$, a basis of $L(K)$ remains a basis of $L(K')$ for every
extension $K'\supset K$. The first row of any basis matrix $H$ is $aA$ with
$A\in M_{1\times2}(B)$, the \emph{first divided row}; it is well defined up to
right multiplication by $\GL_2(B)$.

\begin{lemma}[Constant triple]\label{lem:constant-triple}
If $e_3=e_1e_2$, the reduction $\bar A\in\cO_K^2$ has a unit entry.
\end{lemma}

\begin{proof}
Here $c=[e_1][e_2]-1=a+[e_1]b$, so $(a,[e_1]b)^t\in L(K)$. Writing it as
$Hz$ gives $aAz=a$, so $Az=1$ and the entries of $\bar A$ generate the unit
ideal of the local ring $\cO_K$.
\end{proof}

\subsection{A varying triple}
Let $F=\C_p^\flat$, $V=F^\circ$, $B=W(V)$, $\theta:B\to\cO_{\C_p}$ the usual
map, and $\ell(e)=\log\theta([e])$ for principal units $e$ of $F$; $\ell$ is a
homomorphism with $\ell(e^\beta)=\beta\ell(e)$ for $\beta\in\Z[1/p]\Z_p$. Choose
$w=\epsilon^{1/p}$ with $\theta([\epsilon^{1/p^m}])$ a compatible system of
primitive $p^{m}$-th roots of unity $(m\ge1)$ and $\theta([\epsilon])=1$, and
$u,z\in F$ with $\theta([u])=1+p^2$, $\theta([z])=1+p^2\lambda$, where $\lambda\in
W(\F_{p^2})^\times$ has $\bar\lambda\notin\F_p$. Put $L_1=\ell(u)$,
$L_2=\ell(z)$. Since $\log(1+p^2y)\equiv p^2y\bmod p^3$ for $y\in
W(\F_{p^2})$, $L_1/p^2\equiv1$ and $L_2/p^2\equiv\lambda\bmod p$, so $L_1,L_2$ are
$\Q_p$-linearly independent. Let $v=w/u$, so $\ell(w)=0$, $\ell(v)=-L_1$,
and $v_n=vz^{p^n}$, so $\ell(v_n)=-L_1+p^nL_2$. Choose $n_0$ with
$|z^{p^n}-1|<|v-1|$ for $n\ge n_0$; then $|v_n-1|=|v-1|$.

\begin{lemma}\label{lem:triples-separated}
The triples $(u,v,w)$ and $(u,v_n,w)$, $n\ge n_0$, are pairwise in distinct
Frobenius orbits over every complete algebraically closed rank-one extension
of $F$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:orbits}(2) it suffices to work over $F$. A relation
$e'=e^\beta$ with $\beta\in p^\Z\Z_p^\times$ gives $\ell(e')=\beta\ell(e)$. For
$\{e,e'\}=\{u,w\}$, $\{v,w\}$ or $\{v_n,w\}$ this is impossible because
$\ell(w)=0$ and $\ell(u),\ell(v),\ell(v_n)\neq0$. For $v=u^\beta$ it forces
$\beta=-1$, hence $w=uv=1$, which is false. For $v_n=u^\beta$ it gives
$(1+\beta)L_1=p^nL_2$, contradicting independence.
\end{proof}

\begin{lemma}[Logarithms near $\infty$]\label{lem:log}
Let $e\neq1$ be a principal unit of $F$. For $r_0$ large the series
$\log[e]=\sum_{k\ge1}(-1)^{k+1}([e]-1)^k/k$ converges on $\mathfrak
Y_{[r_0,\infty]}$, $\log[e]=([e]-1)\lambda_e$ with $\lambda_e$ a unit there, and
$\varphi(\log[e])=p\log[e]$ and $x_e\varphi(\lambda_e)=p\lambda_e$.
\end{lemma}

\begin{proof}
The Witt components of $[e]+(-1)$ are polynomials in $e$ over $\F_p$ that
vanish at $e=1$, hence lie in $(e-1)V$. So $[e]-1=\sum_jp^j[c_j^{1/p^j}]$
with $|c_j|\le|e-1|\le|\varpi|^\eta$ for some rational $\eta>0$. On $\mathfrak
Y_{[r_0,\infty]}$ we have $|[\varpi]|\le|p|^{r_0}$, so the $j$-th term is bounded by
$|p|^{j+r_0\eta/p^j}$, and $[e]-1\in p^2\cO^+$ once $r_0\eta\ge2p$. Then
$([e]-1)^k/k\in p^{2k-v_p(k)}\cO^+$, so the series converge,
$\lambda_e=\sum_{k\ge0}(-1)^k([e]-1)^k/(k+1)\in1+p\cO^+$ is a unit, and
$\varphi(\log[e])=\log([e]^p)=p\log[e]$. With $\Lambda(X)=\log(1+X)/X\in\Q[[X]]$
and $X=[e]-1$ we have $\varphi(X)=Xx_e$, where $x_e=\sum_{j<p}(1+X)^j$, and the
identity $Xx_e\Lambda(Xx_e)=pX\Lambda(X)$ in the domain $\Q[[X]]$ gives
$x_e\Lambda(Xx_e)=p\Lambda(X)$; evaluating yields $x_e\varphi(\lambda_e)=p\lambda_e$.
\end{proof}

\begin{proposition}[Varying triple]\label{prop:varying}
For $n\ge n_0$, the first divided row $A$ of $L(F)$ for the units
$(u,v_n,w)$ satisfies $\bar A\in\fm_F\times\fm_F$.
\end{proposition}

\begin{proof}
Let $H$ be a basis matrix, with rows $aA$ and $bA'$ and with
$(1,1)H=cA''$. By Corollary~\ref{cor:grid}, $\varphi(L(F))\subset L(F)$, so
$\varphi(H)=H\Phi$ with $\Phi\in M_2(B)$ and $\det\Phi\in \delta B^\times$,
$\delta=x_ux_{v_n}x_w$. Comparing first rows and using $\varphi(a)=x_ua$ gives
$A\Phi=x_u\varphi(A)$; likewise $A'\Phi=x_{v_n}\varphi(A')$ and
$A''\Phi=x_w\varphi(A'')$. Let $\bar k$ be the residue field of $V$ and
$W(V)\to W(\bar k)$, $f\mapsto f_\infty$, the evaluation at $\infty$. Since
every $x_e$ maps to $p$, $A_\infty\Phi_\infty=p\sigma(A_\infty)$ and $\det\Phi_\infty\in
p^3W(\bar k)^\times$. Thus $A_\infty$ is a morphism from the isocrystal
$D=(L^2,\Phi_\infty\sigma)$, whose slopes add up to $3$, to $M_1=(L,p\sigma)$.

We claim that $M_1$ is not a summand of $D$. Granting this, $A_\infty=0$ by
(Y2), i.e.\ the entries of $A$ lie in $W(\fm_F)$, so $\bar A\in\fm_F\times\fm_F$.

Suppose $M_1\subset D$. Fix $r_0$ so large that $\delta$ is a unit on $\mathfrak
Y_{[r_0,\infty]}$ and Lemma~\ref{lem:log} applies to $u,v_n,w$. Then
$(\cO^2,\Phi\varphi)$ is a $\varphi$-module over $\mathfrak Y_{[r_0,\infty]}$. By
(Y2) there are an isocrystal $N$ and $G\in\GL_2(\cO(\mathfrak
Y_{[r_0,\infty)}))$ with $\Phi\varphi(G)=GN$; by (Y1), $G$ extends to $\mathfrak
Y_{[r_0,\infty]}$, and evaluating at $\infty$ shows $N\cong D$. Choose $\zeta\in
L^2\setminus0$ with $N\sigma(\zeta)=p\zeta$ and put $s=G\zeta$, so
$\Phi\varphi(s)=ps$ and $s$ vanishes at no point. The functions $f_1=aAs$,
$f_2=bA's$, $f_3=cA''s$ on $\mathfrak Y_{[r_0,\infty)}$ satisfy
$f_1+f_2=f_3$ and $\varphi(f_i)=pf_i$; for instance
$\varphi(f_1)=x_ua\varphi(A)\varphi(s)=aA\Phi\varphi(s)=pf_1$. Put
$g_1=\lambda_u^{-1}As$, so $f_1=g_1\log[u]$ by Lemma~\ref{lem:log}. Since
$\varphi(\lambda_u)^{-1}=x_u/(p\lambda_u)$ and $x_u\varphi(A)\varphi(s)=A\Phi\varphi(s)=pAs$,
we get $\varphi(g_1)=g_1$, so $g_1=\alpha\in\Q_p$ by (Y3). Similarly
$g_2=\lambda_{v_n}^{-1}A's=\beta$ and $g_3=\lambda_w^{-1}A''s=\gamma$ with
$\beta,\gamma\in\Q_p$, and $f_2=\beta\log[v_n]$, $f_3=\gamma\log[w]$.

For $N\ge1$ the map $\theta\circ\varphi^N$ has kernel $x_{w^{p^{-N}}}B$, the
$(-N)$-th translate of the third mark, and defines a point $y_N$ of
$\mathfrak Y$ with $\kappa(y_N)\to\infty$; for $N$ large $y_N\in\mathfrak
Y_{[r_0,\infty)}$. There $c$ vanishes, and $\log[e](y_N)=\log\theta([e])^{p^N}=
p^N\ell(e)$. Evaluating $f_1+f_2=f_3$ at $y_N$ gives
$\alpha L_1+\beta(-L_1+p^nL_2)=0$, so $\alpha=\beta=0$ by independence. Hence $As=\alpha\lambda_u=0$ and
$A's=\beta\lambda_{v_n}=0$, so $Hs=0$ and
$abc\,s=\adj(H)Hs=0$. At a point of $\mathfrak Y_{[r_0,\infty)}$ where $abc$
does not vanish this contradicts $s\neq0$ there.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:obstruction}}
Suppose $M$ exists. Let $Q=\Spa(F,V)$ with units $(u,v,w)$ and
$P=\Spa(\prod_{n\ge n_0}V[1/\varpi],\prod_{n\ge n_0}V)$ with units $(u,v_n,w)$ at
the coordinate $n$; the marks of $P$ are $x_u$, $x_{(v_n)_n}$, $x_w$, which are
primitive of degree one since $|v_n-1|$ is constant, and
$P$ is a bounded maximal-plus product
\textup{(}Definition~\ref{def:rectangle}\textup{)}: for the second label choose
$a_n$ with $a_n^\sharp=p$ in the $n$-th untilt; then
$x_{v_n}W=([a_n]-p)W$, and $|a_n|=|v_n-1|^{p-1}$ is constant, so the bounds of
Definition~\ref{def:rectangle} hold with $t=\varpi$; the constant units $u,w$
are treated in the same way.

\emph{Both objects are separated.} A marked map $\Spa(K,\cO_K)\to P$ factors
through a point of $P$, hence \textup{(}as in the proof of
Lemma~\ref{lem:v-cover}\textup{)} through $R_{\mathcal U}/Q_{\mathcal U}$
for an ultrafilter $\mathcal U$; if $\mathcal U$ is principal the units are
$(u,v_n,w)$, and otherwise they are $(u,v,w)$, because $v_n-v$ lies in
$\varpi^m\prod V$ on a cofinite set for every $m$. In both cases
Lemma~\ref{lem:triples-separated} applies. The case of $Q$ is included.

\emph{Frames.} Let $H_Q$ be a basis matrix of $L(F)$ for $(u,v,w)$ and $H_P=(H_n)_n$
with $H_n$ a basis matrix of $L(F)$ for $(u,v_n,w)$. We claim $M|_Q=H_Q\cA^2$
and $M|_P=H_P\cA^2$. By Lemma~\ref{lem:lifting} there are a coordinate
extension $P'$ and a finite partition such that $M=g\cA^2$ on each piece
$P'_k$. At every coordinate $K'_n\supset F$ of $P'_k$, which is separated,
$g_n$ and $H_n$ are bases of $L(K'_n)$ by hypothesis and base change, so
$g^{-1}H_P\in\GL_2(\cA(P'_k))$ by Lemma~\ref{lem:fractions}. Hence
$M=H_P\cA^2$ on every $P'_k$, so on $P$ by Lemma~\ref{lem:local-integral}. The
case of $Q$ is the same with one coordinate.

\emph{A common point.} Let $\mathcal U$ be a nonprincipal ultrafilter on
$\{n\ge n_0\}$, $R=\prod_{\mathcal U}V$, $Q_R=\bigcap_m\varpi^mR$, and as in
the proof of Lemma~\ref{lem:spreading} let $C'$ be the completion of
$\Frac(R/Q_R)$ and $V'$ the closure of $R/Q_R$, an open bounded valuation
subring with $V'\cap\Frac(R/Q_R)=R/Q_R$. Put $\pi=\Spa(C',V')$. The projection
$\prod V\to R/Q_R\to V'$ and the diagonal $V\to R/Q_R\to V'$ define maps
$\pi\to P$ and $\pi\to Q$; they are marked because the image of $(v_n)_n$ in
$R/Q_R$ is that of $v$. The object $\pi$ is separated, as it maps to $Q$.
Thus
\[
  M(\pi)=H_P(\pi)\,W(V')^2=H_Q(\pi)\,W(V')^2,
\]
so $H_Q(\pi)=H_P(\pi)G$ with $G\in\GL_2(W(V'))$. Comparing first rows and
cancelling $a$ gives $A_Q(\pi)=A_P(\pi)G$, where $A_Q$, $A_P=(A_n)_n$ are the
first divided rows. Reduce modulo $p$. By Proposition~\ref{prop:varying} the
entries of $\bar A_P$ lie in $\prod_n\fm_F$, so they are nonunits of $R$,
hence of $R/Q_R$, hence of $V'$. By Lemma~\ref{lem:constant-triple},
$\bar A_Q$ has an entry in $V^\times$, which stays a unit in $V'$. So the
unimodular row $\bar A_Q(\pi)=\bar A_P(\pi)\bar G$ has entries in $\fm_{V'}$, a
contradiction. \qed

\begin{remark}\label{rem:no-contradiction}
The point $\pi$ has the non-maximal plus ring $V'$; at its rank-one
coarsening $(C',\cO_{C'})$ no contradiction arises. Indeed, there the columns
of $H_P(\pi)$ and $H_Q(\pi)$ lie in $L(C')$ and have determinant $abc$ up to
a unit, so both are bases of $L(C')$, and $G\in\GL_2(W(\cO_{C'}))$. The theorem does not
assert that the truncated equations $\ell_i(y)\in K_{i,0}$ fail to define a
locally free sheaf after passing to covers, nor anything about a single
field. Matched bundles on $\mathcal S$ with the rows $X,Y,X+Y$ may exist;
by the theorem their pullbacks differ from $L(F)$ at some field.
\end{remark}

\section{Open problems}\label{sec:open}

\begin{enumerate}
\item \textbf{Mixed prime assignments.} Extend Theorems~\ref{thm:detect}
  and~\ref{thm:exist} to components on which $\lambda$ is not constant, where
  covers are finite grids of covers in several blocks.
\item \textbf{Coincident orbits.} Version~1 asserted that the infinite
  intersections defining the lattices of Theorem~\ref{thm:periodic} are free
  without the distinct-orbit hypothesis. This is withdrawn; we ask whether it
  holds, and what replaces the determinant $d$ when marks share an orbit
  (Lemma~\ref{lem:one-step} treats one modification step).
\item \textbf{Shift conditions on presentations.} Give a presentation-level
  test, in the style of Theorem~\ref{thm:exist}, for the condition that the
  glued module is a generalized absolute shtuka.
\item \textbf{Rank-one tests for existence.} The proof of
  Theorem~\ref{thm:obstruction} shows that on $\mathcal S$, prescribing
  lattices at maximal-plus fields does not determine a locally free module
  (Remark~\ref{rem:no-contradiction}). Decide whether the test of
  Theorem~\ref{thm:exist} can be restricted to maximal plus rings.
\item \textbf{Nonconstant boundary.} Extend Theorem~\ref{thm:one-leg} to
  boundaries $C$ with nontrivial monodromy.
\end{enumerate}


\begin{thebibliography}{99}

\bibitem{BouAC}
N.~Bourbaki,
\emph{Alg\`ebre commutative, chapitres 5 \`a 7},
Masson, Paris, 1985.

\bibitem{DA26b}
L.~Duchet-Annez,
\emph{Arithmetic collision geometry and generalized absolute shtukas},
Hexagon preprint \href{https://hexagonmath.org/abs/2612.05608}{2612.05608} (v3, 2026). Numbered references are to version~3.

\bibitem{DA26e}
L.~Duchet-Annez,
\emph{Single-prime gluing does not produce independent arithmetic directions},
Hexagon preprint \href{https://hexagonmath.org/abs/2612.06087}{2612.06087} (2026).

\bibitem{FF18}
L.~Fargues and J.-M.~Fontaine,
\emph{Courbes et fibr\'es vectoriels en th\'eorie de Hodge $p$-adique},
Ast\'erisque \textbf{406} (2018).

\bibitem{Ked04}
K.~S.~Kedlaya,
\emph{A $p$-adic local monodromy theorem},
Ann.\ of Math.\ (2) \textbf{160} (2004), 93--184.

\bibitem{Ked19}
K.~S.~Kedlaya,
\emph{Some ring-theoretic properties of $\mathbf A_{\inf}$},
in \emph{$p$-adic Hodge Theory}, Simons Symposia, Springer, 2020,
\href{https://arxiv.org/abs/1602.09016}{arXiv:1602.09016}.

\bibitem{Sch17}
P.~Scholze,
\emph{\'Etale cohomology of diamonds},
preprint, 2017, \url{https://arxiv.org/abs/1709.07343}.

\bibitem{Stacks}
The Stacks Project Authors,
\emph{The Stacks Project},
\url{https://stacks.math.columbia.edu}.

\bibitem{SW20}
P.~Scholze and J.~Weinstein,
\emph{Berkeley Lectures on $p$-adic Geometry},
Ann.\ of Math.\ Stud.\ \textbf{207}, Princeton Univ.\ Press, 2020,
\url{https://www.math.uni-bonn.de/people/scholze/Berkeley.pdf}.

\bibitem{Tat67}
J.~Tate,
\emph{$p$-divisible groups},
in: Proc.\ Conf.\ Local Fields (Driebergen, 1966), Springer, 1967, 158--183.

\end{thebibliography}
\end{document}